\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm,headheight=23pt,headsep=8mm,footskip=14mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,array}
\usepackage{xcolor,fancyhdr}
\usepackage[hypertexnames=false,unicode]{hyperref}
\definecolor{darkink}{HTML}{142E42}
\definecolor{tealink}{HTML}{00665F}
\definecolor{slateink}{HTML}{415C70}
\definecolor{lightrule}{HTML}{A9BDBE}
\colorlet{navy}{darkink}\colorlet{ink}{darkink}
\colorlet{greenblue}{tealink}\colorlet{accent}{tealink}
\colorlet{hair}{lightrule}\colorlet{rulec}{lightrule}
\colorlet{muted}{slateink}\colorlet{soft}{slateink}
\definecolor{rust}{HTML}{983D21}
\allowdisplaybreaks[2]
\newcommand{\paperlink}[2]{\href{#1}{\textsf{\small #2}}}
\hypersetup{pdfauthor={Qizheng Duan},pdftitle={A uniform gap and hidden string order in Hida's alternating spin chain},pdfsubject={Dimer-to-Haldane crossover},pdfkeywords={Spin chains, spectral gap, Haldane phase, string order, spectral flow},colorlinks=true,urlcolor=tealink,citecolor=tealink,linkcolor=tealink,hypertexnames=false}
\newtheoremstyle{deep}{7pt}{7pt}{\itshape}{}{\color{navy}\normalfont\bfseries}{.}{.45em}{}
\theoremstyle{deep}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\e}{\mathrm{e}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\ind}{\mathbf1}

\renewcommand{\Re}{\operatorname{Re}}

\newcommand{\barhead}[1]{\smallskip\noindent{\color{greenblue}\sffamily\bfseries#1.}\enspace}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
 {-2.9ex \@plus -1ex \@minus -.2ex}{1.7ex \@plus .2ex}%
 {\normalfont\Large\bfseries\color{navy}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
 {-2.3ex \@plus -.6ex \@minus -.2ex}{1.1ex \@plus .2ex}%
 {\normalfont\large\bfseries\color{navy}}}
\makeatother
\numberwithin{equation}{section}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\ad}{\operatorname{ad}}

\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\kw}[1]{\langle #1\rangle}
\newcommand{\sg}{\mathbf{S}}
\newcommand{\tg}{\mathbf{T}}

\newcommand{\pathcode}[1]{\textsf{\small\color{greenblue}\nolinkurl{#1}}}

\newcommand{\reviewhead}{%
\thispagestyle{titlepage}%
\noindent{\sffamily\small\bfseries\color{tealink}\MakeUppercase{Quantum magnetism}}\hfill
{\sffamily\small\color{slateink}Research manuscript}\par
\vspace{3pt}\noindent{\color{tealink}\rule{\linewidth}{0.72pt}}\par\vspace{6pt}
{\raggedright\color{darkink}\fontsize{20}{23.5}\selectfont\bfseries\noindent A uniform gap and hidden string order\\in Hida's alternating spin chain\par}
\vspace{6pt}
\noindent{\sffamily\bfseries\color{darkink}Qizheng Duan}\hfill
{\sffamily\footnotesize \href{https://orcid.org/0009-0000-9292-3790}{ORCID 0009-0000-9292-3790}}\par
\vspace{1pt}
\noindent{\small School of Future Technology, University of Science and Technology of China\\
Hefei, Anhui 230026, China\enspace $\cdot$\enspace
\href{mailto:duanqizheng@mail.ustc.edu.cn}{\nolinkurl{duanqizheng@mail.ustc.edu.cn}}}\par
\vspace{7pt}\noindent{\color{lightrule}\rule{\linewidth}{0.5pt}}\par\vspace{3pt}
\begingroup\small
\noindent\textsf{\bfseries\color{tealink}Abstract.}\enspace
Hida's alternating spin-$\tfrac12$ chain interpolates between isolated
antiferromagnetic dimers and a spin-one Heisenberg chain. We prove
that the gap stays open along this nearest-neighbor path, with
antiferromagnetic exchange $1$ and ferromagnetic exchange $-g$. For every $g\ge0$ and every ring of at least 72 cells the
gap is at least $\log(80)/4128$, even with an arbitrary rotation on the
closing bond. On the untwisted ring we prove that both Hida's string
correlator and the total-spin string correlator have strictly positive
long-distance limits, uniformly up to the triplet projection. Their
limiting amplitudes are Lipschitz in $g/(1+g)$ and agree at the spin-one
endpoint. The proof combines short-ring thermal bounds with a local
spectral flow whose speed stays bounded in this parameter. A comparison
of positive ground-state amplitudes controls the original microscopic
endpoints after transport. Lean proofs cover the spectral bounds, the
string limits and their joint finite-size and strong-coupling estimates.

\par\medskip\noindent\textsf{\bfseries\color{tealink}Keywords.}\enspace Spin chains, spectral gap, Haldane phase, string order, spectral flow.\par

\par\smallskip\noindent\textsf{\bfseries\color{tealink}Proofs.}\enspace
\paperlink{https://github.com/DamienHarry/hida-spin-chain/tree/v2.0.0}{github.com/DamienHarry/hida-spin-chain\enspace$\cdot$\enspace v2.0.0}
\endgroup\medskip}
\renewcommand{\headrule}{\hbox to\headwidth{\color{lightrule}\leaders\hrule height .45pt\hfill}}
\fancypagestyle{titlepage}{\fancyhead{}\renewcommand{\headrule}{}}
\begin{document}
\reviewhead
\begingroup\small
\tableofcontents
\endgroup
\clearpage
\section{The question and results}\label{sec:model}
Hida's chain \cite{hida} pairs spin halves in two different ways. At
zero ferromagnetic exchange the ground state factors into singlets
\emph{between} cells. At infinite exchange the two spins \emph{within}
each cell form a triplet, leaving an antiferromagnetic spin-one chain.
The question is whether the alternating nearest-neighbor interaction
itself connects these limits without closing the gap. A second question
concerns what a fixed measurement sees along this path. An observable
transported with a gapped ground state can spread over many sites. The
two strings below retain their original one-cell endpoints throughout.

A cell contains two spin-$\tfrac12$ degrees of freedom $L_j,R_j$ and has Hilbert space $\C^2\otimes\C^2$. Write $\sg=\vec\sigma/2$ with the Pauli matrices and put
\begin{equation}\label{eq:model}
 Q_{ab}=\tfrac14 I-\sg_a\cdot\sg_b=\tfrac12(I-\mathrm{Swap}_{ab}),\qquad
 H_n(g)=g\sum_{j=1}^n Q_{L_j R_j}-\sum_{j=1}^n Q_{R_j L_{j+1}} .
\end{equation}
The indices are cyclic. The axes of $\sg_{L_1}$ can be rotated by $G\in\SO(3)$ \emph{in the last intercell term alone}, giving $H_n^G(g)$. We use the antiferromagnetic exchange as energy unit. Thus $n$ counts cells, the two bilinear exchanges are $-g,+1$, and additive constants have no effect on the ordered energy differences. In Hida's notation $g=-J'/J$ and the energy unit is $2J$. We restrict to the branch $g\ge0$.

\begin{theorem}[Gap on the physical ray]\label{th:gap}
For every $0\le g<\infty$, every integer $n\ge72$ and every $G\in\SO(3)$, the eigenvalues of $H_n^G(g)$, ordered with multiplicity, obey
\begin{equation}\label{eq:gap}
 E_1-E_0\ \ge\ \Delta_*:=\frac{\log 80}{4128}\ >\ 10^{-3}.
\end{equation}
In particular the ground state is simple. Both parities of the cell count are included.
\end{theorem}

Let $\tg_j=\sg_{L_j}+\sg_{R_j}$. Write $\kw{\cdot}_{n,g}$ for the \emph{untwisted} ground expectation and $\mathcal R_{a,b}=\prod_{a<j<b}\exp(\ii\pi T_j^z)$ for $1\le a<b\le n$. We distinguish Hida's original string \cite[Eq.~(2.3)]{hida} from the total-spin string of den Nijs and Rommelse \cite{dnr}. They are given by
\begin{align}
 C^{\rm H}_{n,g}(a,b)&=-4\kw{S_{R_a}^z\,\mathcal R_{a,b}\, S_{L_b}^z}_{n,g}, \label{eq:hs}\\
 C^{\rm T}_{n,g}(a,b)&=-\kw{T_a^z\,\mathcal R_{a,b}\,T_b^z}_{n,g}. \label{eq:ts}
\end{align}
For fixed $n$, taking $g\to\infty$ projects each cell onto its triplet. On this space $\sg_{R_j}$ and $\sg_{L_j}$ both compress to $\tg_j/2$, so the resulting Hamiltonian is
\begin{equation}\label{eq:endpoint}
 \tfrac14\sum_j \tg_j\cdot\tg_{j+1}-\tfrac n4 I
\end{equation}
with the corresponding seam. We denote this endpoint by $g=\infty$. Section~\ref{sec:tail} justifies the compression in finite volume. In particular its two string definitions agree.

\begin{theorem}[Two microscopic strings]\label{th:string}
There are continuous real functions $x,m$ on the compactified half-line $0\le g\le\infty$ such that
\[
 \lim_{\min(b-a,n-b+a)\to\infty}
 \big(C^{\rm H}_{n,g}(a,b),C^{\rm T}_{n,g}(a,b)\big)
      =\big(x(g)^2,m(g)^2\big)
\]
uniformly in $g$. They satisfy
\[
 1\ge x(g)\ge m(g)\ge c_*>0,\qquad
 x(0)=1,\quad m(0)=\tfrac12,\quad x(\infty)=m(\infty).
\]
The same values are obtained by taking the thermodynamic limit first. Thus the conventional spin-one Heisenberg string order is strictly positive. The proof gives no useful estimate of its numerical size.
\end{theorem}

To state a quantitative version, put $s(g)=g/(1+g)$ and $s(\infty)=1$.
For $r={\rm H},{\rm T}$ write $y_{\rm H}=x$, $y_{\rm T}=m$ and set
$d=\min(b-a,n-b+a)$. The following estimate separates the effects of
distance and coupling.

\begin{corollary}[Joint limits]\label{cor:rates}
There are finite $L,K,d_0$, independent of the ring and of $g$, such that
$|y_r(g)-y_r(h)|\le L|s(g)-s(h)|$. For $d\ge d_0$,
\begin{align}
 \big| C^r_{n,g}(a,b)-y_r(g)^2\big| &\le \frac K{1+d},\label{eq:rate}\\
 \big| C^r_{n,g}(a,b)-m(\infty)^2\big|
 &\le \frac K{1+d}+\frac{2L}{1+g}.\label{eq:joint}
\end{align}
These estimates hold at $g=\infty$ by continuity and also after taking
$n\to\infty$ first, with $d=b-a$. For each observable $A$ on a fixed
number of cells there is a bulk expectation $\omega_g(A)$ and there
are finite constants $K_A,L_A$ such that, for all sufficiently large $n$,
\begin{align}
 \big|\kw{A}_{n,g}-\omega_g(A)\big|&\le \frac{K_A}{1+n},
       \label{eq:localrate}\\
 \big|\kw{A}_{n,g}-\omega_\infty(A)\big|&\le
       \frac{K_A}{1+n}+\frac{L_A}{1+g}.\label{eq:localjoint}
\end{align}
Here $\omega_\infty$ uses the compression of $A$ to the triplet cells.
\end{corollary}

The string argument uses only the uniform gaps at seam angles $0$ and
$\pi$. Its two steps have different roles. Local spectral flow gives
the limit with a controlled error. The comparison in
Section~\ref{sec:positivity} rules out a zero limit for the specified
endpoints. The constants in the estimates are large. The bounds control
the order of the limits and do not predict the value at small $n$.

\begin{corollary}[Bond response]\label{cor:berry}
For $n\ge72$ and finite $g\ge0$, a $2\pi$ circuit of a single intercell
bond about a fixed axis has ground-state Berry phase $\pi$ modulo $2\pi$.
For an intracell bond the phase is zero. For any two seam rotations
$G,G'\in\SO(3)$ the ground energies satisfy
\begin{equation}\label{eq:flat}
 \big|E_0^G-E_0^{G'}\big|\le 18\exp\!\left(-\frac{n\log80}{4608}\right).
\end{equation}

\end{corollary}

\subsection{Relation to earlier work}
The alternating chain was introduced and studied numerically by
Hida \cite{hida}. Series expansions, finite-temperature studies and
ground-state computations \cite{zheng,casper} gave further evidence for
a smooth crossover. Related exchanges occur in magnetic compounds
\cite{materials,zinc}. The alternating chain also provides a test for
variational quantum circuits \cite{vqe} and a point of comparison for an
$\SU(4)$ extension \cite{capponi}. Theorem~\ref{th:gap} specifies a
uniform bound with a size threshold and an arbitrary closing rotation.

The spin-one endpoint belongs to the integer-spin gap problem
\cite{haldane,aklt}. The spatial transfer argument builds on recent
proofs and certificates for the spin-one chain \cite{openai,lu,odd}.
We use Hermitian transfers, symmetry sectors, polynomial filters,
temperature lifting and the asymmetric purity bootstrap. The signed
comparison for odd rings and general twists follows the approach of
\cite[Secs.~9--12]{odd}. Related certificates use partial eigensystems
\cite{ritz}, two-spin cells with antiferromagnetic bonds \cite{afaf}
and coupling interpolation \cite{kmecl}. An interpolation between the
spin-one Heisenberg and AKLT models uses longer interactions \cite{xu}.
For \eqref{eq:model} the essential additional work is to cover a
continuum of couplings and to control excursions into the cell-singlet
space as its penalty diverges.

The dual variables build on the hidden symmetry of Kennedy and
Tasaki \cite{kt} and its application by Kohmoto and Tasaki to
spin-$\tfrac12$ chains with bond alternation \cite{koht}.
Semidefinite methods give enclosures for individual string lengths
\cite{banerjee}. Here the lower bound survives arbitrarily long strings
and the spin-one limit. The two Berry signs agree with the bond
diagnostic of \cite{hatsugai}. Our statements concern periodic rings
and their local limits. We leave open the optimal gap, the behavior of
open boundaries and the extension to other integer spins.

\barhead{Verification status}
The accompanying Lean development starts with the spin matrices in
\eqref{eq:model}. It supplies the short-ring bounds by exact arithmetic
and proves the gap and both string limits, including
\eqref{eq:rate}--\eqref{eq:localjoint}. It also treats the spin-one
projection, a bounded connecting path and the signs of the two real
ground lines around the bond loops. Appendix~\ref{app:verification}
identifies the statements and distinguishes kernel checks from
floating-point tests.

\barhead{Reading guide}
Sections~\ref{sec:transfer}--\ref{sec:tail} give the gap argument. Sections~\ref{sec:flow}--\ref{sec:string} derive string order using only the stated gap hypothesis. Section~\ref{sec:response} treats the seam response and a bounded interpolation. The appendices explain how the finite inputs are enclosed, how to replay the computations and which formal statements correspond to the results.

\section{A signed spatial transfer and rotation sectors}\label{sec:transfer}
Allow a scalar shift $c$ per cell and write
\[
 Z_m^G(t)=\tr\exp[-t(H_m^G(g)+mcI)] .
\]
Denote the angles $0,\pi,2\pi/3$ by $Z,W,V$, respectively, dropping the superscript for $Z$. The axis is immaterial by global rotation. The shift can depend on $g$, but all lengths, temperatures and twists in an application use the same shift. All logarithms are natural. We use a finite-dimensional version of the transfer arguments of \cite{openai,lu,afaf,odd}.

\subsection{A product formula}
At time $t$ take $M$ slices of width $h=t/M$, set $d=\e^h-1$ and put $D=\exp(-hgQ_{LR}/2)$. With the identity letter and three spin letters set
\[
 B_0=C_0=\sqrt{1+d/4}\,I,\qquad B_a=\sqrt d\, S_R^a,\quad
 C_a=-\sqrt d\, S_L^a\qquad (1\le a\le3).
\]
The crossing gate $\exp(hQ)=I+dQ$ equals $\sum_a B_a\otimes C_a$ across consecutive cells. The different intercell bonds use disjoint constituent spins. Sandwich their product between two layers of $D$, include the scalar factor $\e^{-hmc}$, and raise the step to power $M$. The trace tends to $Z_m(t)$ by the product formula. A seam rotation simply rotates one end of its gate.

For words $\alpha,\gamma$ of length $M$ on the letters define
\begin{equation}\label{eq:T}
 T_{\alpha,\gamma}=\e^{-tc}\tr_{LR}
           \prod_{r=1}^M(D C_{\alpha_r}B_{\gamma_r}D).
\end{equation}
Expanding the gates and collecting the traces on cells gives at finite $M$
\[
 Z_{m,M}^G(t)=\tr(T^m\rho(G)),\qquad
 \rho(G)=(1\oplus G)^{\otimes M}.
\]
Reversing the seam convention replaces $G$ by its inverse, a conjugate rotation. Time reversal on both spins followed by interchange is antiunitary. It fixes $D$, swaps the two types of letters and conjugates the trace. Since $B_a$ commutes with $C_b$, $T$ is Hermitian. Rotating both spins gives $[T,\rho(G)]=0$ for every $G$. Thus the spatial eigenvalues are real, and a twist multiplies their contributions by phases of modulus one. Odd lengths require their signs.

We shall only take limits of traces and inequalities. For example, at positive $t$ and even $a\le b$,
\begin{equation}\label{eq:even-norm}
 Z_a(t)^{1/a}\ge Z_b(t)^{1/b} \quad (b\ \text{even})
\end{equation}
by monotonicity of the finite vector norms. In particular a nonpositive shifted ground energy on a longer even ring implies the same fact on all shorter even rings, by taking $t\to\infty$ after the product-formula limit.

\subsection{Exchange terms that overlap}\label{sec:match}
For the projected chain, or the interpolation in Section~\ref{sec:response}, use the following version. Write the Hamiltonian as on-cell penalties, a scalar $mc'I$ and $-\sum_i K_i$, where $K_i=\sum_\ell B_\ell(i) C_\ell(i+1)$. Each species of vector letters transforms under rotations and the cell antiunitary exchanges $B,C$. Use $B_a=T^a,C_a=-T^a$ for the unscaled spin-one antiferromagnet, with the spin-one time reversal. The two-species version for the interpolation uses
\[
 B_{1a}=\sqrt u S_R^a,\quad C_{1a}=-\sqrt u S_L^a,\qquad
 B_{2a}=\sqrt{1-u}\,T^a/2,\quad C_{2a}=-\sqrt{1-u}\,T^a/2 .
\]
Incorporate any constant per bond in $c'$. Replace the crossing product at one time step by
\[
 \sum_{\mathcal M} h^{|\mathcal M|}\prod_{i\in\mathcal M} K_i ,
\]
where $\mathcal M$ ranges over matchings of the cycle including the empty one. Each $K_i$ is Hermitian, and factors in a matching commute. The sum is $I+h\sum_i K_i+O(h^2)$ at fixed size, hence positive for small enough $h$. Including $D$ on both sides and the scalar gives $I-hH+O(h^2)$ for the shifted Hamiltonian. Its $M$th power converges in norm by telescoping. In \eqref{eq:T} put $c'$ in place of $c$ and replace $C_\alpha B_\gamma$ at one slice by $X_{\alpha\gamma}$ with
\[
 X_{00}=I,\quad X_{\ell0}=\sqrt h C_\ell,\quad X_{0\ell}=\sqrt h B_\ell,\quad
 X_{\ell k}=0 \quad(\ell,k\ne0).
\]
A cell hit twice in a slice contributes zero. This enforces the matching condition and preserves both the antiunitary exchange and rotation covariance. A twist inserts the same rotation on each vector species. This supplies a common Hermitian transfer at all lengths for these models too.

\subsection{Three lists of signed moments}\label{sec:sectors}
Take the Klein four group of coordinate half turns and the identity. Its commuting signs split the word space into a trivial and three nontrivial character spaces. Cyclic permutation of the axes matches the three nontrivial spectra, with multiplicity. Denote one such list by $N$. On the trivial character space split the cyclic rotation into eigenspaces of $1,\zeta,\bar\zeta$, where $\zeta=\e^{2\pi\ii/3}$. The rotation $(x,y,z)\mapsto(-y,-x,-z)$ normalizes the Klein group and takes the cyclic rotation to its inverse. The two non-real character spaces consequently have identical spectra. Call either list $O$, and the remaining list $J$.

Use a subscript $m$ for the sum of $m$th powers in a list. The cyclic rotation permutes the nontrivial Klein spaces without diagonal blocks. Thus at finite cutoff, and by trace limits for the moment notation,
\begin{equation}\label{eq:sectors}
 \begin{array}{lll}
 Z_m=J_m+3N_m+2O_m,& W_m=J_m-N_m+2O_m,& V_m=J_m-O_m,\\[2pt]
 J_m=(Z_m+3W_m+8V_m)/12,&N_m=(Z_m-W_m)/4,&
 O_m=(Z_m+3W_m-4V_m)/12.
 \end{array}
\end{equation}
In particular the entire invariant Klein contribution is $(Z_m+3W_m)/4=J_m+2O_m$. Only even powers are presumed nonnegative. There is no assumption of a limiting list of transfer eigenvalues.

\section{From one finite input to every larger ring}\label{sec:prop}
For even $n$ let
\[
 P_s(n,t)=\frac{Z_{2n}(t)}{Z_n(t)^2},\qquad
 P_\tau(n,t)=\frac{Z_n(2t)}{Z_n(t)^2}.
\]
The second is the purity (sum of squared probabilities) of normalized Gibbs weights. The first is a limit of purities of nonnegative spatial weights $\lambda_i^n$ after normalization. Both belong to $(0,1]$.

\begin{proposition}[Common criterion]\label{pr:prop}
Suppose $n_0\ge2$ is even, $0<t_0\le129$ and
\begin{equation}\label{eq:deficits}
 1-P_s(n_0,t_0)\le0.113,\qquad
 1-P_\tau(2n_0,t_0)\le0.135 .
\end{equation}
Then for every integer $m\ge n_0$ and every seam rotation the gap is at least $\log(80)/(32t_0)$.
\end{proposition}

\subsection{Iteration}
For probabilities $x_i$ set $d=1-\sum x_i^2=2\sum_{i<j}x_ix_j$. The deficit after squaring and normalizing is at most
\[
 f(d)=\frac{d^2}{2(1-d)^2}
\]
by $\sum_{i<j}x_i^2x_j^2\le(\sum_{i<j}x_ix_j)^2$. Use the identities
\begin{align*}
 P_s(n,2t)&=P_s(n,t)^2 P_\tau(2n,t)/P_\tau(n,t)^2,\\
 P_\tau(4n,t)&=P_\tau(2n,t)^2 P_s(2n,2t)/P_s(2n,t)^2 .
\end{align*}
Suppose $p,q$ bound the respective deficits at $(n,t)$ and $(2n,t)$. Dropping the denominators, first squaring the spatial weights and then the thermal weights, gives the ordered update at $(2n,2t)$ and $(4n,2t)$
\begin{equation}\label{eq:iteration}
 R(p,q)=(1-p)^2(1-q),\quad
 p'= f(1-R(p,q)),\quad q'= f(1-R(q,p')).
\end{equation}
The right sides are increasing in their deficit inputs on $[0,1)$. We may round them up, including $p'$ before using it to bound $q'$. This asymmetric update follows \cite{lu}.

\subsection{Signed lengths and arbitrary seam rotations}
Here is a version of the comparison in \cite[Sec.~12]{odd}. Let $n\le m\le2n$, $n$ even, $r=m/n$ and $R=R(p,q)>1/2$. Use $M$ slices at $t$ and $2M$ at $2t$. The physical step at a fixed length is identical. Set $H=Z_{n,M}(t)^2$ and form the weights $y_i=|\lambda_i(2t,2M)|^n/H$ from the spatial transfer at $2t$. Positivity of the physical step for large $M$ gives
\[
 \sum_i y_i\le1,\qquad R_M=\sum_i y_i^2
  =\frac{Z_{2n,2M}(2t)}{Z_{n,M}(t)^4}
  \longrightarrow P_s(n,t)^2P_\tau(2n,t)\ \ge R .
\]
Thus eventually $v=\max_i y_i\ge R_M>1/2$ and $R_M\le v^2+(1-v)^2$. Simultaneous diagonalization with the seam insertion, the reverse triangle inequality and positivity of the physical trace imply
\[
 1\ge\frac{Z^G_{m,2M}(2t)}{H^r}
   \ge v^r-(1-v)^r\ge 2v-1\ge\sqrt{2R_M-1}.
\]
Indeed the other terms have absolute sum at most $(1-v)^r$. The penultimate inequality follows by concavity in $v\in[1/2,1]$ for $1\le r\le2$. At $t$, taking absolute values yields $Z^G_{m,M}(t)^2\le H^r$. Sending $M$ to infinity gives
\begin{equation}\label{eq:twisted-purity}
 \frac{Z^G_m(2t)}{Z^G_m(t)^2}\ge \sqrt{2R-1},\qquad
 \sqrt{2R-1}\le\frac{Z^G_m(2t)}{Z_n(t)^{2r}}\le1 .
\end{equation}
The argument never assigns a positive sign to an odd spatial power. It also allows an arbitrary phase on the largest term.

For $R\ge2/3$ let $a,b$ be the two largest normalized Gibbs weights at $(m,t,G)$ and let $c_0$ be their distribution's purity. We have $a\ge c_0\ge1/\sqrt3>4/7$ and $R\le z=(1+c_0^2)/2$. Now
\[
 z^2+(1-z)^2=(1+c_0^4)/2\le c_0\le a^2+(1-a)^2 ,
\]
where the first inequality follows from $c_0^3+c_0^2+c_0-1\ge0$. The quadratic is increasing above $1/2$, so $a\ge R$. In particular
\begin{equation}\label{eq:odds}
 \exp[-t(E_1^G-E_0^G)]=b/a\le(1-R)/R .
\end{equation}

\subsection{Rational bounds on every scale}
At scale $i$ use $n=2^i n_0,\ t=2^i t_0$. The first five updates of \eqref{eq:iteration}, rounded up to millionths, give
\[
\begin{array}{c|rr|c}
 i&10^6p_i&10^6q_i&\text{lower bound on } R_i\\\hline
 0&113000&135000&2/3\\
 1&110163&125981&2/3\\
 2&98999&102556&2/3\\
 3&69414&55853&4/5\\
 4&24878&11316&9/10\\
 5&2030&316&1-3/400
\end{array}
\]
At $i<5$ the lower bounds give $(R_i/(1-R_i))^{32}\ge80^{2^i}$. If both inputs are at most $\varepsilon\le1/400$, then $1-R\le3\varepsilon$ and $f(3\varepsilon)\le5\varepsilon^2\le\varepsilon$. This applies to both ordered updates. Thus at $i=5+j$ both deficits are at most
\[
 \varepsilon_j=\frac{1}{5\cdot80^{2^j}},\qquad
 (1-R_i)/R_i\le5\varepsilon_j.
\]
Equation~\eqref{eq:odds} proves the proposition on every interval $[2^i n_0,2^{i+1}n_0]$. Finally $\log 80=6\log2+\log(5/4)>4+2/9>4128/1000$ by $\log u\ge2(u-1)/(u+1)$ for $u\ge1$.

\section{The four finite inputs}\label{sec:seeds}
The shift $c$ cancels from both purities. We choose it so that an explicit untwisted trial at length $2n$ (or a longer even length) has shifted energy at most zero. As a result $Z_{2n}(t)>1$ at every positive time, including the case of a zero-energy trial. The table gives the bounds to be proved. Intervals are closed at every finite endpoint.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Coupling $g$ & $n$ & $t$ & $k$ & $1-P_s(n,t)$ & $1-P_\tau(2n,t)$\\
\midrule
$[0,5/2]$ &24&42&8&$<0.083$&$<0.075$\\
$[5/2,11/2]$&40&66&16&$<0.112$&$<0.130$\\
$[11/2,2000]$&72&129&30&$<0.106$&$<0.127$\\
$[2000,\infty)$&56&$9B_0/5<90$&20&$<0.113$&$<0.135$\\
\bottomrule
\end{tabular}
\end{center}
Here $k$ is an auxiliary ring length and $B_0$ is defined in \eqref{eq:tail-params}. Each row suffices in its interval by Proposition~\ref{pr:prop}. We first record three elementary tools.

\subsection{From powers to longer rings}
For real eigenvalues $\lambda_i$, suppose $\sum_i|\lambda_i|^d\le L$ and $|\lambda_i|\le u$, where $u^d\le L\le2u^d$. At any $s\ge d$,
\begin{equation}\label{eq:fill}
 \sum_i|\lambda_i|^s\le u^s+(L-u^d)^{s/d}.
\end{equation}
Indeed the nonnegative masses $|\lambda_i|^d$ are individually capped by $u^d$. Increasing their total to $L$ if necessary and moving mass from smaller to larger entries until one fills or the other empties increases the convex power sum. Without an individual cap we use $L^{s/d}$. The strict upper tests below pass to all sufficiently fine finite transfers. Non-strict conclusions follow by continuity of the bounds.

\subsection{Larger inverse temperatures and Gibbs weights}
If the largest shifted physical weight on $2n$ cells at time $b$ is at least one and the \emph{sum of the remaining weights} is at most $Y$, then for $t=\alpha b$, $\alpha\ge1$,
\begin{equation}\label{eq:q}
 1-P_\tau(2n,t)\le 1-(1+Y^\alpha)^{-2}.
\end{equation}
Bound the sum of powers of the remaining weights by the power of their sum, and keep just the leading term in the numerator of the purity. In particular a total trace bound $C$ at $b$ lets us take $Y=C-1$.

For even $k$, put $A=(Z_k+3W_k)/4$ and $B=(Z_k-W_k)/4$ at $b$. These are nonnegative transfer moments. The two physical traces at $3b$ are individually bounded by the cubes of the traces at $b$. If $A\le a$ and $B\le b_1$, then
\begin{align}
 Z_k(3b)&\le(a+3b_1)^3,\label{eq:z3}\\
 \tfrac14(Z_k(3b)+3W_k(3b))&\le a^3+9ab_1^2+6b_1^3 .\label{eq:klein3}
\end{align}
For the second line use $[(A+3B)^3+3(A-B)^3]/4=A^3+9AB^2+6B^3$ \emph{before} applying the upper bounds. This avoids subtracting an upper bound in a lower-bound position.

\subsection{Concentration of the spatial weights}\label{sec:concentrate}
Set $h=n/k>1$ with $n,k$ even. At time $t$, let $Z_k(t)<D$ and $(Z_k(t)+3W_k(t))/4<S\le D$, with $Z_{2n}(t)>1$. For all sufficiently fine transfers $w_i=\lambda_i^k\ge0$ have total $<D$, invariant Klein total $<S$, and $\sum_i w_i^{2h}>1$. If $D z^{2h-1}<1$, then some $w_0>z$. If $3z>D$, this entry belongs to the trivial Klein subspace, since every other sector occurs three times.

For $w_0>z$ let $x$ be the remaining mass in the invariant subspace, so $0\le x\le S-z$. Each other Klein subspace has mass at most $(D-z-x)/3$. For $r\ge1$ convexity in $x$ gives
\begin{equation}\label{eq:F}
 \sum_{i\ne0} w_i^r\le F_r(z)=
 \max\left\{3((D-z)/3)^r,\ (S-z)^r+3((D-S)/3)^r\right\}.
\end{equation}
The test $(z')^{2h}+F_{2h}(z)<1$ then raises the lower threshold to $z'$. Keeping only the leading term in the purity numerator and passing to the trace limit yields
\begin{equation}\label{eq:p}
 1-P_s(n,t)\le1-\big(1+z^{-h}F_h(z)\big)^{-2}.
\end{equation}
If only the total bound is used, take $F_r(z)=(D-z)^r$. All constants in the tests are rational, and fractional powers in their evaluation are bounded by raising rational endpoints to integer powers.

\section{The compact coupling interval}\label{sec:compact}
Here we state the finite trace tests, why they suffice, and the results of the arithmetic verification. The constructions of the trial states, spectral enclosures and continuum comparisons are in Appendices~\ref{app:trial}--\ref{app:arithmetic}. No assumption on the accuracy of a numerical eigenvector or a tensor optimization enters the tests. All terminating decimals used in inequalities are exact rationals.

\subsection{Four cells for $0\le g\le 5/2$}
On each of 27 intervals a 48-cell trial gives an affine shift. At time 14 write $Z,W,V$ for the three four-cell traces, and $z,w,v$ for their individual upper bounds. Use $A=(Z+3W)/4$ and $B=(Z-W)/4$. We have $0\le W\le Z$ and $0\le V\le A$ by \eqref{eq:sectors}. Concentrating fourth powers separately in each list gives
\begin{align*}
 J_8+2O_8&\le J_4^2+2O_4^2=(A^2+2V^2)/3\le H,\\
 Z_8(14)&\le (A^2+2V^2)/3+3B^2\le U,\\
 H&=\big(((z+3w)/4)^2+2v^2\big)/3,\qquad
 U=H+3((z-w)/4)^2 .
\end{align*}
The last upper bound on $Z_8$ requires an argument because $W$ occurs with a minus sign. First increase $Z$ to $z$ at fixed $W,V$, permissible since $B\ge0$. For $W\ge z/3$, replacing $V$ by $v$ and then $W$ by $w$ can only increase the expression. The latter difference is $(w-W)(3(w+W)-2z)/8$. For $W\le z/3$ use $V\le(z+3W)/4$ to bound the expression by $(z^2+3W^2)/4\le z^2/3$. This suffices since
\[
 U-z^2/3=(3w-z)^2/24+((2v)^2-z^2)/6\ge0
\]
by the panel check $z\le2v$. In particular $U=(z^2+3w^2+8v^2)/12+(z-w)^2/8$. The last term accounts for the full threefold multiplicity of the nontrivial Klein sectors.

The half-turn trace at eight cells is at most $H$. Cubing physical weights gives
\[
 Z_8(42)\le U^3,\qquad
 (Z_8(42)+3W_8(42))/4\le(U^3+3H^3)/4 .
\]
Dropping negative contributions in the individual fourth moments also gives
\[
 Z_{48}(14)\le ((z+3w+8v)/12)^{12}+3(z/4)^{12}+2((z+3w)/12)^{12}.
\]
The three upper bounds have maxima at most $1.733360586$, $1.298847817$ and $1.328685255$, respectively. For $n=24,k=8,h=3$ take $D=1.734,S=1.300$. Starting at $0.88$ the thresholds $0.99$ and $0.999$ pass \eqref{eq:F}. Equations~\eqref{eq:p} and \eqref{eq:q} with $Y=0.34$, $\alpha=3$ give $p\le0.082955936$ and $q\le0.074205061$, proving the first row.

\subsection{Six cells for $5/2\le g\le11/2$}
Use a 144-cell trial on each of 60 intervals. Equation~\eqref{eq:even-norm} transfers the energy condition to 80 cells. At time 22, set $u=1.00435$ and $c_1=0.12$. The tests are
\[
 J_6<1.04,\quad N_6<0.284,\quad O_6<0.030,\quad
 J_6-2c_1 J_5+c_1^2 J_4 < u^4(u-c_1)^2 .
\]
The smallest certified slack among these tests is at least $0.000104445$. The last form sums $x^4(x-c_1)^2$ on the $J$ list. At $|x|\ge u$ a single term would meet or exceed the threshold, so $|x|<u$. At even $\ell=16,80$ the two Klein moments are bounded by
\[
 a_\ell=u^\ell+(1.04-u^6)^{\ell/6}+2(0.030)^{\ell/6},
 \qquad b_\ell=(0.284)^{\ell/6},
\]
respectively, by \eqref{eq:fill}. At $\ell=16$ the bounds \eqref{eq:z3}--\eqref{eq:klein3} are below $D=1.630$ and $S=1.250$. At $\ell=80$ we have $a_{80}+3b_{80}<1.416$. Use $n=40,k=16,h=5/2$ at $t=66$. The thresholds of Section~\ref{sec:concentrate} are $0.88,0.998,0.9995$ in sequence, starting with $D(0.88)^4<1$. Equations~\eqref{eq:p} and \eqref{eq:q} with $Y=0.416$, $\alpha=3$ give spatial and thermal deficits below $0.112$ and $0.130$.

\subsection{Ten cells for $11/2\le g\le2000$}\label{sec:ten}
This interval requires signed combinations of several lengths, as well as simultaneous control of the leading and subleading sectors. Use a 144-cell trial per interval and time 43. For any polynomial $p$, let $J[p]=\sum_j [x^j]p\, J_j$ and likewise for $N$. Set
\[
 u=1.0024,\quad v=0.888,\quad
 P=x^3(21x^2-2x-4),\quad Q=x^3(12x^2-x-3),\quad R=x^4(x+1).
\]
The $Q$ here is a polynomial. Only powers $6,\ldots,10$ occur in the six tests
\begin{equation}\label{eq:six}
 \begin{array}{lll}
 J_{10}<1.045,&N_{10}<0.415,&O_{10}<0.043,\\
 J[P^2]<P(u)^2,&N[Q^2]<Q(-v)^2,&N[R^2]<R(v)^2 .
 \end{array}
\end{equation}
On 165 contiguous closed intervals, a rebuild gave the following lower bounds on the relative slacks $(\text{threshold}-\text{upper bound})/\text{threshold}$. They are rounded down for display.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$J_{10}$&$N_{10}$&$O_{10}$&$J[P^2]$&$N[Q^2]$&$N[R^2]$\\
\midrule
$0.001680$ & $0.005183$ & $0.015490$ & $0.001110$ & $0.010645$ & $0.537918$\\
\bottomrule
\end{tabular}
\end{center}
For $y\ge0$, expand $P^2$ at $\pm(u+y)$, $Q^2$ at $-(v+y)$ and $R^2$ at $v+y$. Each constant is at least the corresponding threshold and every nonconstant coefficient is positive, as checked by binomial expansion. Since each test sums squares, $J$ has spectral cap $u$, and $N$ has cap $v$ on both sides. By \eqref{eq:fill} upper bounds on the two Klein moments are
\begin{align*}
 a_\ell&=u^\ell+(1.045-u^{10})^{\ell/10}+2(0.043)^{\ell/10},\\
 b_\ell&=v^\ell+(0.415-v^{10})^{\ell/10}.
\end{align*}
The totals in both capped lists are between one and two caps in the upper-bound calculation. At $\ell=30$ the right sides of \eqref{eq:z3} and \eqref{eq:klein3} are below $D=1.576102$ and $S=1.250038$. Also $a_{144}+3b_{144}\le1.412252604661$. At $n=72,k=30,h=12/5$, $D(0.88)^{19/5}<1$ and the next two exclusion tests \eqref{eq:F} at $0.99$ and $0.999$ give upper bounds $0.961438580878$ and $0.996836634358$. Formula~\eqref{eq:p} gives $p\le0.105882721764$. Taking $Y=a_{144}+3b_{144}-1$ and $\alpha=3$ in \eqref{eq:q} gives $q\le0.126664509988$. This proves the third row.

\section{Strong ferromagnetic exchange}\label{sec:tail}
The unbounded tail requires care. A comparison that loses the norm of every crossing interaction on a large ring would give an error growing with length. We only compare a fixed collection of small rings and keep part of the second-order correction on both sides.

\subsection{Projected chain}
Write $N=\sum Q_{L_jR_j}$, $V=-\sum Q_{R_jL_{j+1}}$ with the chosen seam, $P=\mathbf1_{\{N=0\}}$, $P^\perp=I-P$. In this section $N,V$ denote operators. Set
\[
 \kappa=700741/500000,\qquad e=(1+\kappa)/4=0.6003705,
\]
and write the compression as
\[
 A=P(V+neI)P=\tfrac14\Big(\sum_j\tg_j\cdot\tg_{j+1}+n\kappa I\Big)
\]
acting on $P$, with the last term of the exchange sum twisted when required. On $P^\perp$, $N\ge I$. At fixed $n$ the min--max principle gives upper bounds from the compression, and completing the square gives
\[
 gN+V+neI\ \succeq\
 \big(A-2n^2/(g-n)\big)\oplus \tfrac12(g-n)I_{P^\perp}
 \quad(g>n)
\]
since $\|V\|\le n$. Thus the lowest $\dim P$ levels converge with multiplicity, and all others diverge. Ground projections converge when the limiting lowest level is simple, by the energy bound on $N$ and finite-dimensional compactness. No interchange of the ring and coupling limits has been used.

Use $Z^\infty_s,W^\infty_s$ for the traces of $A$ on $s$ cells. At time $49$, the following centers in units of $10^{-6}$ are taken from \cite[Table S2]{lu}. Their verification here is separate from the original computations. Each of the 18 intervals rebuilt as in Appendix~\ref{app:spectra} lies within $10^{-6}$ of its center in the reported run. The proof only uses an error of $30\cdot10^{-6}$.
\[
\begin{array}{r|rr@{\qquad}r|rr@{\qquad}r|rr}
 s & Z & W &s & Z & W &s & Z & W\\\hline
 4&124885379&65757&7&54069&1920414&10&2654823&675419\\
 5&2925&2960742&8&4639283&510140&11&377629&1314544\\
 6&12870614&286599&9&195455&1514846&12&1900547&787405
\end{array}
\]

Use only Klein sectors here. For $(Z+3W)/4$ and $(Z-W)/4$ the twelfth moments are bounded by $j=1.0657205$ and $b=0.2783155$, respectively. The spectral caps are $u=1.001351$ and $v=0.871256$. For completeness, apply the two filters of \cite[Eq.~(S52)]{lu} given by $x^4 f(x)^2$ with respective coefficient lists for $f$, starting at power zero,
\[
 (7,17,-280,-185,1000),\qquad (12,0,-394,0,1000).
\]
For the sum on a list, multiply out the filter and use the center of each moment with the sign of its coefficient to add the worst error. For either sign substitute $x=\pm(\mathrm{cap}+y)$ in the filter. Its constant exceeds that sum bound and every higher coefficient is positive. The strictly positive margins ensure the caps hold at sufficiently fine cutoff. By \eqref{eq:fill}, for even $s\ge12$,
\begin{align}
 J(s)&=u^s+(j-u^{12})^{s/12},\qquad
 M(s)=J(s)+3\big(v^s+(b-v^{12})^{s/12}\big),\label{eq:M}\\
 Z_s^\infty(49)&\le M(s),\qquad W_s^\infty(49)\le J(s). \nonumber
\end{align}
The half-turn trace subtracts one nontrivial sector. The projected trial of Appendix~\ref{app:trial} gives $\min A<0$ at 144 cells without twist, hence at every shorter even length by \eqref{eq:even-norm}.

\subsection{Local cost of virtual singlets}\label{sec:cluster}
Put $B=P^\perp VP$ and let $D_N$ be $N^{-1}$ on $P^\perp$ and zero on $P$. On $P$ put $K=B^*D_NB$. For $n\ge5$ we use
\begin{equation}\label{eq:cluster}
 0.211\,nI-3.3408A\ \preceq K\preceq\ 0.329\,nI+3.1104A .
\end{equation}
To see the local structure, let $V_i$ be bond $i$, $A_i=P(V_i+eI)P$ and $P_S$ the projector with exactly the singlet cells $S$. Define
\[
 F_i=P_{\{i\}}(V_{i-1}+V_i)P,\qquad D_i=P_{\{i,i+1\}}V_iP .
\]
Different singlet sets are orthogonal. A single bond makes at most two singlets, and $D_N$ weighs a pair by $1/2$. Thus
\[
 K=\sum_i K_i,\qquad
 K_i=F_i^*F_i+\tfrac14(D_{i-1}^*D_{i-1}+D_i^*D_i).
\]
On five consecutive triplet sites the checker verifies
\[
 cI+\sum_{i=1}^4 a_i A_i-\sigma\sum_{i=2}^4 w_i K_i\succeq0
\]
with the following coefficients.
\[
\begin{array}{c|r|rrrr|rrr}
 \sigma&c&\multicolumn{4}{c|}{10^4 a_i}&\multicolumn{3}{c}{10^4 w_i}\\\hline
 +1&0.329 &4806&10746&10746&4806&2256&5488&2256\\
 -1&-0.211&5718&10986&10986&5718&4078&1844&4078
\end{array}
\]
Both rows of $w$ sum to one after rescaling. Translating and summing yields \eqref{eq:cluster}. Any seam on the four edges of a segment can be removed by rotating whole cells, which preserves every $P_S$.

For the exact test, take the unnormalized triplets $00,01+10,11$ and singlet $01-10$ (ket brackets suppressed). Their squared norms are $1,2,1,2$. In this basis eight times $V_i$ and 256 times $K_i$ are integral matrices, computed by the middle-bit interchange and the forward and return blocks above. The return block is the metric adjoint. Multiply each row of the five-site test by the corresponding squared norm to obtain the symmetric quadratic form. After clearing denominators, fraction-free elimination checks positive leading minors in every magnetization block, of dimension at most 51. The implementation is \pathcode{Spin/tail.py}.

\subsection{A two-sided finite-volume comparison}
For $g\ge2000$ let
\begin{equation}\label{eq:tail-params}
 a=\frac{0.211}{g+80},\quad b_g=\frac{0.329}{g-54},\quad
 c_g=1-\frac{3.1104}{g-54},\quad B_0=\frac{49}{c_g},\quad
 \widehat H=gN+V+(e+a)nI .
\end{equation}
On even rings $12\le n\le120$ the untwisted $\widehat H$ has strictly negative ground energy. In fact take a projected unit ground vector $\psi$ and use the trial $\psi-D_N B\psi/(g+en)$. The complementary block before adding $an$ is bounded above by $(g+en)N$ since $V\preceq0$. The unnormalized trial energy is at most
\[
 \kw{A}_\psi-\frac{\kw{K}_\psi}{g+en}
 <-\frac{0.211n}{g+en}.
\]
On the complementary subspace $0<D_N\preceq I$. Orthogonality and the
upper bound in \eqref{eq:cluster} give
\[
 \|\psi-D_N B\psi/(g+en)\|^2
 =1+\frac{\|D_N B\psi\|^2}{(g+en)^2}
 \le 1+\frac{\kw K_\psi}{(g+en)^2}
 \le 1+\frac{0.329\,n}{(g+en)^2}.
\]
Even the weaker numerator $n^2$ suffices. Indeed,
$en+n^2/(g+en)<80$, so adding $an$ times the squared norm costs
less than $0.211 n/(g+en)$. The shifted trial energy is negative.

With or without the twist the complementary block before adding $an$ dominates $(g-54)N+6I$, since $120(1-e)+6<54$. Completing the square costs $K/(g-54)$ on $P$. Hence
\begin{equation}\label{eq:block}
 \widehat H\succeq (c_g A-(b_g-a)nI)\oplus6I_{P^\perp}.
\end{equation}
One has $49\le B_0<50$ and $B_0(b_g-a)<s_0=0.00333$ by checking $g=2000$, since both positive factors decrease. Also $4^{120}\e^{-294}<\eta:=10^{-20}$. In the rest of the section finite-$g$ traces use the shift of $\widehat H$. Ordered eigenvalue comparison gives
\begin{align}
 Z_n(B_0)&\le \e^{s_0 n} M(n)+\eta,\qquad
 W_n(B_0)\le \e^{s_0 n} J(n)+\eta,\label{eq:Zstrong}\\
 \sum_{j\ge1}\e^{-B_0 E_j(\widehat H)}&\le \e^{s_0 n}(M(n)-1)+\eta
 \quad\text{without twist}.\label{eq:Rstrong}
\end{align}
Indeed the lowest level on the right of \eqref{eq:block} is in the projected block for the untwisted system. Before the scalar correction its weight at the comparison temperature already exceeds one. Drop precisely this level on each side. No assumption that all the projected energies come first is needed.

\subsection{The final input}
At $t=9B_0/5$, raising the bounds \eqref{eq:Zstrong} at 20 cells to the $9/5$ power gives $Z_{20}(t)<D=1.748$ and $W_{20}(t)<E=1.198$. Use $S=(D+3E)/4$ with $k=20,n=56,h=14/5$. The first threshold $z=0.88$ works since $D^5 z^{23}<1$ and $3z>D$. The successive thresholds $0.995,0.999,0.9995$ pass \eqref{eq:F}. At 112 cells take $Y$ equal to the right side of \eqref{eq:Rstrong}. The scalar bounds \eqref{eq:p}, \eqref{eq:q} at $\alpha=9/5$ give
\[
 1-P_s(56,t)\le0.1126715261,\qquad
 1-P_\tau(112,t)\le0.1345526601.
\]
This completes the four ranges and, with the arithmetic of the
appendices, proves Theorem~\ref{th:gap}. In the last range we can
retain $n_0=56$ and use
\[
 32t=\frac{32\cdot9\cdot49}{5c_g}
 \le\frac{32\cdot9\cdot49}{5(1-3.1104/1946)}<2827 .
\]
The finite-dimensional min--max comparison at the start of this
section passes the bound $\log(80)/2827$ to \eqref{eq:endpoint} at
each fixed $n\ge56$, including its twists. For the conventional
spin-one Hamiltonian $\sum_j\tg_j\cdot\tg_{j+1}$ the corresponding
lower bound is $4\log(80)/2827$.

\section{Local spectral flow at unbounded coupling}\label{sec:flow}
The gap controls changes of a ground vector, but a bound independent of
$g$ on its derivative would cost an infinite time to reach the triplet
chain. We first extract a factor $(1+g^2)^{-1}$ from the local
generator. The other potential difficulty is the speed of propagation
at large $g$. Commutation of the penalty terms removes that dependence.
We use the spectral-flow construction of \cite{bmns,locality}.

\subsection{A single generator for both sectors}
Consider a real symmetric Hamiltonian $H(g)=gN+V$ on a ring. The terms
of $N$ are commuting real local projections. Both $N$ and $V$ are sums
of translates of a fixed finite list of real symmetric terms of bounded
norm and range. The relevant symmetries commute with each term. In each
of the sectors we use, the real ground line is simple and separated
from the rest of that sector by $\delta>0$, uniformly in $g$ and ring
size. The energies of different sectors may coincide.

Write $L=\ad H=[H,\,\cdot\,]$. A local term of $V$ splits into integer
frequencies under conjugation by $\exp(\ii tN)$. Only projections
meeting its support take part, since all the others commute through.
Summing by frequency gives $V=\sum_k V_k$, $[N,V_k]=kV_k$ and
$V_k^{\mathsf T}=V_{-k}$. The spectral projections of the local penalty
sum are real, so each $V_k$ is real. Define
\[
 C=\sum_{k\ne0} V_k/k,\quad V_0=V-[N,C],\quad R=[C,V_0],
 \qquad D_1=R-[V,C]-N,\quad E=[V,R].
\]
All five operators have decompositions into uniformly bounded
finite-range terms. In a commutator only overlapping supports
contribute. In the dual chain \eqref{eq:dual} a kinetic move can
change at most two penalties, so there is the simpler formula
$C=(5\ad N-(\ad N)^3)V/4$.

The identity that yields integrability is
\begin{equation}\label{eq:comm}
 L^2 C+L D_1-E=-(1+g^2)LN.
\end{equation}
Indeed $LC+D_1=g(V-V_0)+R-N$. Apply $L$ and use
$LV=-gLN$ and $LV_0=[[N,C],V_0]=[N,R]$. This proof involves no
division by $g$ or by an energy difference.

Choose an even real smooth function $h$ equal to one on
$[-\delta/2,\delta/2]$ and zero for $|\omega|\ge\delta$. Let $w$
be its even real Schwartz kernel, normalized by
$h(\omega)=\int_\R w(t)\exp(\ii t\omega)\,\dd t$.
For $\tau_t A=\exp(\ii tH)A\exp(-\ii tH)$ set
\begin{align*}
 F_0 A&=A-\int_\R w(t)\tau_t A\,\dd t,\\
 F_1 A&=-\ii\int_\R w(t)\int_0^t \tau_v A\,\dd v\,\dd t .
\end{align*}
Their multipliers at energy difference $\omega$ are
$f_0=1-h$ and $f_1=f_0/\omega$, with $f_1(0)=0$. In particular
$F_0=L F_1$. Use the generator
\begin{equation}\label{eq:flow}
 K(g)=\frac{F_0^2 C+F_0F_1D_1-F_1^2 E}{1+g^2}.
\end{equation}
Equations~\eqref{eq:comm} and \eqref{eq:flow} give
$K=-F_1^2 L N$. In a real energy basis the entry $K_{ab}$ is
$-\omega f_1(\omega)^2 N_{ab}$, $\omega=E_a-E_b$. Hence $K$ is
real skew, vanishes between equal energies and preserves the sectors.
From a sector ground vector to an excited vector in the same sector
its entry is $-N_{a0}/(E_a-E_0)$. Differentiating the eigenvalue
equation gives exactly this entry for the derivative of the normalized
real ground vector. Its component along the vector vanishes. Thus the
solution of $U'=K U$, $U(0)=I$, transports both ground vectors with
their continuous real signs.

\subsection{Uniform approximation by local unitaries}
We detail the support estimates since a direct application of
finite-range propagation to $H(g)$ would give constants growing with
$g$. The two formulas for $F_0,F_1$ use only real-time evolution,
an identity term and averages against a kernel with moments of every
order. The extra integration in $F_1$ costs at most a factor $|t|$.

For clarity, let $h_Z(v)$ be a time-dependent interaction with supports $Z$ on a ring and let $a_Z=\sup_v\|h_Z(v)\|$ on the evolution interval. Repeated labels are allowed. For an increasing submultiplicative weight $w$ with $w(0)=1$, write
\[
 M_w=\sup_x\sum_{Z\ni x}|Z|w(\diam Z)a_Z.
\]
For duration $\ell$, observables of supports $X,Y$ and the corresponding Heisenberg evolution $\tau$, a useful commutator bound is
\begin{equation}\label{eq:lr}
 \|[\tau(A_X),B_Y]\|\le
 2\|A_X\|\|B_Y\|\e^{2M_w\ell}
 \sum_{x\in X}w(\dist(x,Y))^{-1}.
\end{equation}
To verify it, maximize the commutator norm over $\|A_X\|\le1$, writing $C_X(v)$ for the result. Differentiation and the Jacobi identity give a norm-preserving commutator evolution and a remainder bounded by $2\sum_{Z\cap X\ne\varnothing}a_Z C_Z(v)$. With $r_x=w(\dist(x,Y))^{-1}$, one has
$\sum_{Z\cap X\ne\varnothing}a_Z\sum_{z\in Z}r_z\le M_w\sum_{x\in X}r_x$.
The integral inequality for the maximum of $C_X/\sum_{x\in X}r_x$ gives \eqref{eq:lr}. This argument works in reverse time as well.

If one keeps only terms contained in the radius-$b$ neighborhood $I_b$ of $X$, the error for $A_X$ is at most
\begin{equation}\label{eq:trunc}
 2\ell\|A_X\|\e^{2M_w\ell}
 \sum_{x\in X}\sum_{Z\not\subset I_b}
      a_Z\,w(\dist(x,Z))^{-1}.
\end{equation}
This follows by differentiating the composition of one evolution with the inverse of the other and applying \eqref{eq:lr} to each omitted term. For uniform finite range and bounded density use $w(r)=\e^r$, giving $O_X(\ell\e^{c\ell-b})$. For $w(r)=(1+r)^p$, $p>1$, the inner sum is $O_p(M_w(1+b)^{1-p})$. Indeed charge a term to a nearest site. Terms of diameter at most $b/2$ must be at distance at least $b/2$. Larger ones cost an additional $(1+b/2)^{-p}$ in the sum of their norms at each site. At each positive distance a ring has at most two sites from a fixed point.

The constants for real-time evolution in the Fourier integral can be made independent of $g$. Pass to the interaction picture for $gN$. Conjugation by $\e^{\ii tgN}$ enlarges a local support by at most one layer of the commuting projections, with unchanged norm. This applies both to each term of $V$ and to the original observable. The remaining time-dependent evolution therefore has uniformly bounded finite range and density. Truncating this interaction-picture evolution a fixed buffer inside a radius-$b$ interval gives an error at most $\|A_X\|\min(2,C_X |t|\e^{c|t|-b})$, enlarging the constant for the buffer. Truncated dynamics use only data on that interval, including the projections used for conjugation. The prescription is identical on large rings in local coordinates. It respects the symmetries because the retained terms do. Taking the skew or real part when appropriate preserves the error estimate.

For a filtered local term, split the outer integral at
$|t|=b/(2c+2)$. The error is $O_{X,p}((1+b)^{-p})$ for each fixed
$p$. For two successive filters one can instead split the double
integral at $|t_1|+|t_2|=b/(2c+2)$, since the two real-time
evolutions compose. The extra factors $(1+|t_1|)(1+|t_2|)$ are
integrable against the two Schwartz kernels. Taking real skew parts
preserves the bounds.

Work from now on with $s=g/(1+g)$. In this variable the prefactor
in \eqref{eq:flow} becomes $(1+g)^2/(1+g^2)\le2$. Approximate each
translate of the numerator on successively larger intervals and
telescope the approximants, ending with the exact term on a full
ring. The resulting interaction has bounded $M_w$ for every fixed
polynomial weight $w$. Indeed there are $O(1+b)$ translates of a
radius-$b$ term covering a given site, each of size $O(1+b)$, and
the norm of a difference of successive approximants decreases faster
than any fixed inverse power of $1+b$.

In particular \eqref{eq:trunc} with $w(r)=(1+r)^2$, over an
$s$-interval of length at most one, approximates $U^*AU$ by a
conjugation supported in a buffer of width $b$ with error at most
$C_A/(1+b)$. The reverse evolution gives the same estimate for
$UAU^*$. We can use the same local conjugation whenever the buffer
and the fixed margin for its construction embed in the rings under
comparison. It preserves the sector symmetries and the norm of $A$.
At fixed size the generator is bounded for $0\le s<1$, so both
the local and full unitaries extend continuously to $s=1$ by the
Cauchy criterion. No derivative at $s=1$ is required. Finally, for
a fixed local $A$, summing the norms of commutators of the scaled
generator with $A$ gives a Lipschitz bound for $U^*AU$ independent
of the ring. This yields the same bound for its matrix elements in
any fixed pair of unit vectors.

\section{Strictly positive string order}\label{sec:string}
We prove Theorem~\ref{th:string}. The two sectors of a common dual Hamiltonian will be reached from the ordinary and half-turn rings. Local transport supplies one operator with a large matrix element between their ground vectors. A path comparison then proves strict positivity for the particular bare endpoint in the conventional string. This last step is essential because the transport could otherwise dress that endpoint by a complicated neighborhood operator.

\subsection{A binary dual chain}
Use Pauli matrices $X,Z$, so $2S^z=Z$. The singlet projection is
$(1-Z_aZ_b)(1-X_aX_b)/4$. Let $\eta=+1$ for the ordinary ring and $-1$ for a closing $\pi$ rotation about $z$. Conjugate by both $Z$ matrices on every odd cell. The intracell terms stay fixed. Every nonclosing intercell factor $1-X_a X_b$ becomes $1+X_aX_b$ and the closing factor becomes $1+qX_aX_b$ with $q=(-1)^n\eta$. The strings are unchanged.

The conserved parity $\prod_j(-Z_{L_j}Z_{R_j})$ equals $+1$ in both physical ground states. At $g=0$ the intercell dimers, including the twisted dimer, have opposite spins on each bond in the $Z$ basis. The assertion then follows by continuity and simplicity. On this parity subspace use signs $\delta_j,p_j$ to write the physical $Z$ values as
\begin{equation}\label{eq:binary}
 Z_{L_j}=p_{j-1}\delta_j,\qquad Z_{R_j}=-\delta_jp_j.
\end{equation}
Once $p_n$ is chosen, recursion determines all signs. Closure is precisely the parity condition. Simultaneous reversal of both registers gives the other representative. Choose $p_n=1$ and send the physical basis vector to
\[
 (|\delta,p\rangle+q|-\delta,-p\rangle)/\sqrt2 .
\]
This is an isometry onto the $q$-space of simultaneous reversal. Flipping both intracell spins flips $\delta_j$. Flipping an intercell pair flips $p_j$ and, at $j=n$ only, multiplies by $q$ because the representative changes. The latter sign cancels the closing sign of the Hamiltonian.

Apply Hadamards on the $\delta$ registers, now called $d$. We obtain the joint product-symmetry sector $D P=q$ of
\begin{align}
 H^{\rm d}(g)&=g\sum_j P_j-\sum_j B_j,\qquad
 D=\prod_j Z_{d,j},\qquad P=\prod_j X_{p,j},\label{eq:dual}\\
 P_j&=\tfrac14(1+Z_{p,j-1}Z_{p,j})(1-Z_{d,j}),\qquad
 B_j=\tfrac14(1+X_{d,j}X_{d,j+1})(1+X_{p,j}).\nonumber
\end{align}
The two symmetries commute separately with every term. Both $P_j$ and $B_j$ are projections. Define
\[
 X_j=X_{d,j},\qquad M_j=X_j(1-Z_{p,j-1}Z_{p,j})/2.
\]
Before the Hadamards, $T_j^z=\delta_j(p_{j-1}-p_j)/2$ and $\exp(\ii\pi T_j^z)=p_{j-1}p_j$. The interior product telescopes to $p_a p_{b-1}$. Consequently the operators in \eqref{eq:hs} and \eqref{eq:ts}, with their indicated factors and signs, become $X_aX_b$ and $M_a M_b$, respectively. Each single endpoint reverses $D$ and preserves $P$.

\subsection{Nonnegative vectors and the two parities}
In the joint $Z$ basis, $P_j$ is diagonal and $B_j$ has nonnegative
entries. We need a nonnegative vector in each joint space
$(D,P)=(\sigma,+1)$, $\sigma=\pm1$. To locate those spaces, set
\begin{equation}\label{eq:cat}
 F_\pm=|\pm X\rangle_d^{\otimes n}\otimes|+X\rangle_p^{\otimes n},
 \qquad \phi_\pm(0)=(F_+\pm F_-)/\sqrt2 .
\end{equation}
Here $|\pm X\rangle=(|+Z\rangle\pm|-Z\rangle)/\sqrt2$. These vectors
have energy $-n$. In the sector $DP=q$ the physical ground vector
therefore starts with $P=+1$. Simplicity and continuity keep that
eigenvalue fixed. Combining the untwisted and half-turn rings gives
a simple lowest line in each of the two indicated joint spaces, with
the same lower bound on the gap. The assignment of the two physical
rings interchanges at odd $n$.

Taking entrywise absolute values preserves the $D$ support and the
$P$ symmetry and cannot raise the energy. In each joint space this
selects a unique nonnegative unit vector $\phi_\sigma(g)$ by
simplicity. The choice is continuous, for instance by taking absolute
values of local continuous choices. It is translation invariant since
a translate has all the same properties. No bound on the difference
of the two ground energies is needed.

For $Y=X,M$ set $y_n(g)=\langle\phi_-(g),Y_i\phi_+(g)\rangle$ and
denote the two values by $x_n,m_n$. Translation invariance removes
the dependence on $i$. The entries of $M_i$ are bounded between zero
and those of $X_i$, whence
\[
 0\le m_n(g)\le x_n(g)\le1,\qquad m_n(0)=\tfrac12,\quad x_n(0)=1 .
\]
The initial values follow from \eqref{eq:cat} and the probability
$1/2$ of opposite neighboring $p$ signs.

\subsection{From two transition amplitudes to two string limits}
Apply Section~\ref{sec:flow} to \eqref{eq:dual}. Both sectors evolve
with the same $U$. Approximate $U^*Y_iU$ by a local conjugate $A_i$
supported within radius $b_0$ of $i$. The error is at most
$C/(1+b_0)$, uniformly in $g$ and in all rings large enough to carry
the same local construction. The operator $A_i$ is Hermitian, of norm
at most one and odd under $D$. When the interval is proper,
$\langle F_+,A_i F_-\rangle=0$ because an untouched $d$ factor is
orthogonal. The diagonal entries are opposite since $D$ exchanges
$F_+$ and $F_-$. It follows that
\[
 \langle\phi_-(0),A_i\phi_+(0)\rangle
 =\langle F_+,A_iF_+\rangle .
\]
The right side is independent of the ring. Comparison at fixed $b_0$,
then $b_0\to\infty$, proves uniform convergence to a function $y(g)$.
The commutator bound at the end of Section~\ref{sec:flow} makes the
limit Lipschitz in $s$, including the continuous extension to $s=1$.

For two disjoint approximants leaving at least one other site, the
cross terms of $A_a A_b$ vanish. The diagonal entries agree and each
factors into the product of the two one-point values. We can take
$b_0$ proportional to the shorter arc length $d$, for example
$\lfloor d/10\rfloor$ once $d$ is large. The errors from the two
operator replacements and from squaring the local values are then
$O((1+d)^{-1})$. This proves \eqref{eq:rate} in either parity. At
fixed separation one proper interval containing both approximants
suffices to give a thermodynamic limit. The estimate passes to this
limit. At fixed $n$, the projection in \eqref{eq:endpoint} identifies
both terminal correlators with the same spin-one observable. Passing
to large $d$ and using nonnegativity gives $x(\infty)=m(\infty)$.
Now \eqref{eq:joint} follows from $1-s(g)=1/(1+g)$ and
$|u^2-v^2|\le2|u-v|$ on $[0,1]$.

\subsection{A lower bound for a fixed endpoint}\label{sec:positivity}
It remains to exclude $m(g)=0$. Conjugating $X_i$ in the opposite
direction gives an operator with transition amplitude exactly one.
This alone says little about $M_i$, which acts only at a wall
$p_{i-1}\ne p_i$. We show that a bounded amount of local transport
can be converted to a wall transition at a cost independent of $g$.

\barhead{A local inequality}
Regard signs as bits, with addition denoting flips. The four moves
$u=u_i(\alpha)$, $\alpha\in\{0,1\}^2$, optionally flip $d_i,d_{i+1}$
together and optionally flip $p_i$. Thus
$(B_i v)(x)=\frac14\sum_\alpha v(x+u_i(\alpha))$.
A violation at $j$ means $d_j=-1$ and $p_{j-1}=p_j$ in sign
notation. Say that $x$ is clear at $i$ if neither $i$ nor $i+1$
has a violation. For either nonnegative ground vector $v=\phi_\sigma$
and any $K_0>0$, define
\begin{equation}\label{eq:local}
 w(x)=\ind_{\{x\ {\rm clear\ at}\ i\}}
             \big(v(x+u)-K_0 v(x)\big)_+ .
 \qquad\text{Then}\qquad \|w\|_2^2\le 12/K_0 .
\end{equation}
To prove the estimate, let $N(x)$ count violations and put
$\lambda(x)=gN(x)-E_\sigma$. The eigenvector equation reads
$\lambda(x)v(x)=\sum_j (B_j v)(x)$. The flip $u$ preserves $D$
and commutes with global $p$ reversal. Clearness is also invariant
under that reversal. Thus $w$ belongs to the same joint sector as $v$.

When $w(x)>0$, only the penalties at $i,i+1$ can change, and both
are zero at $x$. Hence $\lambda(x)\le\lambda(x+u)$. Subtract the
two ground equations with weights $1,-K_0$ at $x+u,x$.
For $j\notin J_i=\{i-1,i,i+1\}$ the moves at $j$ preserve
clearness at $i$ and commute with $u$. Their difference is bounded
above by $(B_jw)(x)$. For $j\in J_i$, discard the negative terms
except for $-K_0v(x+u)/4$ from $j=i$. Since $v(x+u)\ge w(x)$,
\[
 w(x)\Big(\lambda(x)w(x)-\sum_j(B_jw)(x)\Big)
 +\frac{K_0}{4}w(x)^2
 \le w(x)\sum_{j\in J_i}(B_jv)(x+u).
\]
The inequality is automatic where $w=0$. After summation the first
term is nonnegative by minimality in the joint sector. Each summand
on the right contributes at most one by Cauchy--Schwarz,
$\|B_j\|\le1$ and $0\le w(x)\le v(x+u)$. This proves \eqref{eq:local}.

\barhead{Transporting an overlap}
For a relation $\mathcal R$ on pairs of configurations use the quantity
\[
 S(\mathcal R)=\max_t\sum_x
 v_-(x)v_+(x+t)\ind_{\mathcal R}(x,x+t),\qquad v_\pm=\phi_\pm(g).
\]
Suppose $\mathcal R'$ allows a preliminary move at $i$ of the first
argument, with the \emph{destination} clear at $i$, before requiring
$\mathcal R$. Sum over the four possible moves. For each move put
$z=x+u$ and use $v_-(x)\le K_0v_-(z)+w(z)$ at a clear destination.
The other configuration is $z+(t+u)$. The term involving $w$ costs
at most $\sqrt{12/K_0}$ by \eqref{eq:local}. Taking $K_0=12/\eta^2$
gives
\begin{equation}\label{eq:dist}
 S(\mathcal R')\le 4\eta+48\eta^{-2} S(\mathcal R)
 \qquad(\eta>0).
\end{equation}
The same argument works on the other side. After any fixed number
$\ell$ of prescribed move locations, the bound has the form
$\epsilon+C(\epsilon,\ell)S(\mathcal R)$ for every $\epsilon>0$.
Indeed at the first step take $4\eta=\epsilon/2$ and apply induction
with error $\epsilon\eta^2/96$ for the remaining steps.

\barhead{Producing a wall}
Index a proper interval by $0,\ldots,k$ and reserve one further cell
$k+1$. Suppose $x,y$ agree outside the interval and have opposite
$D$ parities. On each configuration visit $i=0,\ldots,k$ in order.
Use the twin flip if necessary to set $d_i=+1$ and at the same
step set $p_i=-p_{i+1}$. The destination is clear at $i$, regardless
of the new $d_{i+1}$. Then visit $i=0,\ldots,k-1$ to set $p_i=+1$
while leaving all $d$ signs fixed. These destinations are again clear.
The resulting configurations agree in all $p$ signs and in all $d$
signs except $d_{k+1}$, which must differ by parity. They have a wall
at $k+1$.

For that final relation $S(\mathcal R)\le m_n(g)$ by definition of
$M_{k+1}$. The two walks use $2k+1$ prescribed locations each. For
any shift $t$ supported on the original interval, every nonzero term
below has the required opposite parities. Consequently
\begin{equation}\label{eq:inside}
 \sum_x v_-(x)v_+(x+t)\le\epsilon+C_k(\epsilon)m_n(g).
\end{equation}
The constants depend on neither the ring nor the coupling.

\barhead{Returning to the microscopic endpoint}
Choose a fixed interval large enough to approximate $UX_iU^*$ by a
norm-one observable $A$ on it within $1/2$, using
Section~\ref{sec:flow}. For all sufficiently large $n$ and every
finite $g$, this gives $|\langle v_-,A v_+\rangle|\ge a$ with a fixed
$a>0$. Every matrix entry has modulus at most one. Grouping entries
by their shifts, at least one of the $4^{k+1}$ local shifts has overlap
at least $a/4^{k+1}$. Take $\epsilon=a/(2\cdot4^{k+1})$ in
\eqref{eq:inside}. This bounds $m_n(g)$ away from zero uniformly.
The bound passes first to the uniform limit and then to $g=\infty$,
completing the proof of Theorem~\ref{th:string}.

\section{Seam response and a bounded path}\label{sec:response}
\subsection{A flat energy with a nontrivial sign}
For each bond allow a rotation of one of its two spin vectors. Changing the frame at each constituent puts all rotations onto one seam. Indeed one can choose frames successively on the open path left by deleting that bond. Each frame change is implemented by a spinor lift. The spectra at fixed rotations therefore obey Theorem~\ref{th:gap}, also when the chosen bond is intracell.

Time reversal commutes with every such Hamiltonian and squares to $+I$ for an even number of spin halves. The simple ground line has a local normalized real section, in the sense of this antiunitary. Its Berry connection vanishes in that gauge by reality and normalization. The remaining sign around a loop cannot change with $g$, since the ground projection is continuous on the whole cylinder. At $g=0$ a full turn of an intercell bond acts on one singlet by a spinor that ends at $-I$. The real section changes sign. An intracell turn has no effect at zero coupling. This proves the Berry assertion of Corollary~\ref{cor:berry} and explains why moving a seam at a fixed angle alone would not determine the phase of a loop. With a closing $z$ half turn, the product of the physical $x$ half turns commutes with the Hamiltonian. Its sign on the ground line is $-1$, by the anticommuting spinor lifts on the twisted singlet, whereas it is $+1$ with no twist. These are the signs for the stated cell cut.

There is also a quantitative energy estimate. Use the notation of Section~\ref{sec:prop}, at scale $i=5+j$ and $n=2^i n_0\le m\le2n$. The largest Gibbs probability at $2t$ is at least the one at $t$, hence at least $R_i$. By \eqref{eq:twisted-purity},
\[
 R_i\sqrt{2R_i-1}
 \ \le\ \frac{\e^{-2t(E_0^G+mc)}}{Z_n(t)^{2m/n}}\ \le1 .
\]
The denominator is the same for every rotation. Since $R_i\ge1-3\varepsilon_j$, any two ground energies differ by at most
\[
 \frac{-\log(R_i\sqrt{2R_i-1})}{2t}
 \le \frac{9\varepsilon_j}{t}.
\]
Here $-\log(1-x)\le2x$ for $0\le x\le1/2$. For $i=5+j$ the scale satisfies $m\le 64\cdot72\cdot2^j$.
Thus $\varepsilon_j\le\exp(-m\log80/4608)/5$. Since the initial
inverse temperatures used here are at least one, the estimate gives
\eqref{eq:flat}. Below the first such scale, $m\le2304$ and changing
one negative projection changes the ground energy by at most one.
Here $18\exp(-m\log80/4608)\ge18/\sqrt{80}>1$. For general relations
between twists and bulk observables see \cite{watanabe}.

\subsection{A finite-strength connector}
For an explicit bounded path, hold the penalty at $g=5000$ and replace bond $V_i$ by
\begin{equation}\label{eq:connector}
 V_i(u)=u\big(\sg_{R_i}\cdot\sg_{L_{i+1}}-\tfrac14 I\big)
 +(1-u)\big(\tg_i\cdot\tg_{i+1}/4-\tfrac14 I\big),\quad 0\le u\le1 .
\end{equation}
Rotate both exchanges coherently at the seam. Each term lies between $-I$ and zero, since the second is an average of four pair exchanges with their constants. In the notation of Section~\ref{sec:tail}, $A$ is unchanged and the off-diagonal block becomes $uB$, since $\tg_i$ preserves the cell spin. The projected trial still gives a strictly negative shifted untwisted energy with shift $e$ per cell. Formula~\eqref{eq:block} holds with $a=0$ and
\[
 c_g=1-3.1104u^2/(5000-54),\qquad b_g=0.329u^2/(5000-54).
\]
Again $49/c_g<50$ and $49 b_g/c_g<0.00333$. The remaining strong-coupling input and Proposition~\ref{pr:prop} apply verbatim, using the matching transfer of Section~\ref{sec:match}. In fact $32t=32\cdot(9/5)\,49/c_g\le2827$ even at the
worst value $u=1$. The resulting bound is $\log(80)/2827$ on every
ring with at least 56 cells throughout the connector.

At $u=0$ every cell spin is conserved. A normalized state with a specified nonempty set of singlet cells cannot minimize the energy. Replacing a singlet by a triplet of zero spin expectation leaves both incident expected exchange energies unchanged and removes a penalty of 5000. This comparison is valid using a spin-one magnetic-zero vector, since the singlet subspace was one dimensional. Thus the endpoint has precisely the embedded spin-one ground state. Concatenating $0\le g\le5000$ with \eqref{eq:connector} from $u=1$ to zero gives a bounded path of rotation-invariant pair interactions without a twist. The additional exchanges span up to three microscopic spacings. The proof of Theorem~\ref{th:gap} does not use the connector.

\subsection{Local expectations and the excitation inequality}\label{sec:bulk}
The local limit in Corollary~\ref{cor:rates} may be proved directly on
the physical chain. Apply Section~\ref{sec:flow} in the full space,
where the cell penalties commute. For a fixed observable $A$, take a
buffer of width $\lfloor n/20\rfloor$ and compare two rings of lengths
$n$ and $n'\ge n$. At $g=0$ the state is a product over intercell
singlets. It has the same restriction to the common enlarged interval
on both rings once a complete dimer fits beyond each end. Each
replacement of $U^*AU$ by the common local conjugate costs
$O_A((1+n)^{-1})$. Letting $n'\to\infty$ proves \eqref{eq:localrate}.
The Lipschitz bound in $s$ passes to the limit with the same constant,
which gives \eqref{eq:localjoint}. Uniformity also allows one to take
$g\to\infty$ first on each ring. This identifies $\omega_\infty$ with
the triplet expectation.

\barhead{A local formula in the dual representation}
For completeness, the Lean proof reuses the two-sector transport.
Although \eqref{eq:binary} requires a choice of representative, an
arbitrary physical observable on cells $1,\ldots,k$ has a dual
representative on $0,\ldots,k$ for its ground expectation. Here is
the formula for the untwisted ring. Write signs as $(-1)^a$ for
bits $a$ and perform all bit operations modulo two. For $z=(z_L,z_R)$ put
\[
 W_j(z;x)=2^{-1/2}\,
  \ind_{\{z_L+z_R=p_{j-1}+p_j+1\}}
  (-1)^{p_j+d_j p_{j-1}+d_j z_L}.
\]
Let $W(z;x)$ be the product over the ring and $W_I(z;x)$ the product
over $I=\{1,\ldots,k\}$. The isometry back to the physical subspace
acts as $W/\sqrt2$ on the relevant dual vectors. This phase convention
combines the alternating $Z$ rotations and the Hadamards in
Section~\ref{sec:string}. In $W^*AW$ each exterior cell contributes
an inner product. It vanishes unless the two $d$ bits agree there and
the two successive $p$ differences agree. Hence the difference of the
$p$ registers is constant on the exterior arc, including its two ends
$k$ and $0$.

Reversing all $p$ signs in a column $y$ multiplies it by
$(-1)^n D(y)$, equal to one on the untwisted sector in use. Its
ground coefficient is unchanged because $P=+1$. Pairing the two
columns therefore lets us impose $p_k(x)=p_k(y)$ and cancels the
factor $1/2$ from the two isometries. The exterior entries now agree,
and the contracted observable on $0,\ldots,k$ has kernel
\[
 \widehat A(x,y)=
 \ind_{\{x_0=y_0,\ p_k(x)=p_k(y)\}}
 \sum_{z,z'} \overline{W_I(z;x)}\,A(z,z')\,W_I(z';y).
\]
It is independent of $n$. At $g=0$ the two diagonal expectations of
any proper-interval observable in $\phi_+$ and $\phi_-$ agree by
\eqref{eq:cat}. This permits comparison of rings of opposite parity as
well. The same local estimate now applies to $\widehat A$.

\barhead{Excitations created by local operators}
Take the untwisted ground vector $\Omega_n$ and apply the finite
gap inequality to $A\Omega_n$. The commutator $[H,A]$ uses only
terms meeting the support of $A$, so one buffer cell at each end
suffices to pass to the local limit. For all finite $g$ this gives
\begin{equation}\label{eq:bulk}
 \Re\,\omega_g(A^*[H,A])\ \ge\
 \Delta_*\big(\Re\,\omega_g(A^*A)-|\omega_g(A)|^2\big).
\end{equation}
For the projected chain use the finite-volume gap
$\log(80)/2827$ in the units of \eqref{eq:endpoint}.
A matrix on $k$ spin-one sites lifts by the cell isometry to an
operator on $k$ spin pairs, extended by zero on the orthogonal
complement of the triplets. It commutes with the full triplet
projection, so compression respects the commutator. The constant
shift drops out. This proves the corresponding inequality for the
spin-one limit, with the gap multiplied by four for unit exchange.
The assertion tests local excitations in the periodic limit and
leaves uniqueness among all algebraic ground states open.

\subsection{What distinguishes the two claims}
A gapped path transports observables by conjugation. Even when that conjugation preserves the symmetry, the image of a one-site endpoint typically acts on a neighborhood of the site. This distinction has a concrete consequence here. In the dual variables the transported $U X_i U^*$ always has transition matrix element one, but the physical total-spin string uses $M_i$, which annihilates every configuration without a wall at $i$. A lower bound for the former operator alone leaves open the possibility of zero overlap for the latter.

The independent $p$ flip and the paired $d$ flip are both terms of a
single local average $B_i$. This lets the walk create a wall and move a
negative $d$ sign in one step, with no loss that depends on $g$. The
commuting penalty makes the amount of transport needed for that
comparison uniform as well. The gap calculation can be checked
independently of both arguments.

\subsection{Finite rings as a check on conventions}
For orientation, here are untwisted ground expectations at separation three, rounded to six decimals. We use small sizes to permit a direct calculation in both bases. The last row is computed separately on the projected spin-one chain.
\begin{center}
\begin{tabular}{@{}rcrrcrr@{}}
\toprule
&\multicolumn{3}{c}{$n=6$ cells}&\multicolumn{3}{c}{$n=7$ cells}\\
\cmidrule(lr){2-4}\cmidrule(l){5-7}
$g$&&$C^{\rm H}$&$C^{\rm T}$&&$C^{\rm H}$&$C^{\rm T}$\\
\midrule
0&&1.000000&0.250000&&1.000000&0.250000\\
1&&0.919334&0.346887&&0.920357&0.345862\\
5&&0.578893&0.419500&&0.602502&0.420863\\
20&&0.439518&0.406250&&0.461622&0.418938\\
100&&0.404916&0.398737&&0.423355&0.415110\\
$\infty$&&0.396640&0.396640&&0.413932&0.413932\\
\bottomrule
\end{tabular}
\end{center}
The program \pathcode{review/string_control.py} in the package root independently diagonalizes the microscopic and dual matrices at $4\le n\le7$ and the five finite couplings, with and without a closing half-turn. Across the 40 ground energies and 360 string comparisons, the two implementations agree within $6\cdot10^{-14}$ in the recorded run. These are floating-point diagnostics of the normalization, endpoints and parity assignment. They are not inputs to the proof or estimates of the infinite-distance limits.

\par\bigskip
\appendix
\section{Variational inputs on finite rings}\label{app:trial}
File paths in the appendices are relative to \pathcode{cert/} unless otherwise indicated. Only the stored integers and the verification algorithm are used. A record need not be optimal at its nominal coupling, or at any coupling.

\subsection{Physical convention and contractions}
On alternate cells rotate both spins by $\ii\sigma_y$. This preserves each intracell singlet and changes each intercell singlet into $(|00\rangle+|11\rangle)/\sqrt2$ up to sign. Trial lengths are even, so this also holds on the closing bond. This change of basis is used only in the trial computation.

In that basis use the periodic amplitude $\tr\prod_{r=1}^{L} A_{i_rj_r}$ with real integer matrices satisfying $A_{ij}^{\top}=A_{ji}$. Choose a positive scale $S$ and define
\[
 T=S^{-1}\sum_{ij}A_{ij}\otimes A_{ij},\quad
 C=A_{01}-A_{10},\quad B_{ij}=\sum_k A_{ik}A_{kj},
\]
\[
 D_1=\frac{C\otimes C}{2S},\quad
 D_2=\frac{\sum B_{ij}\otimes B_{ij}}{2S^2}.
\]
Here $T$ is the symmetric norm transfer of the trial, distinct from the thermal transfer. Contracting the periodic amplitudes shows that the scaled squared norm is $\tr T^L$. The two singlet expectations per bond are
\begin{equation}\label{eq:r}
 r_h=\frac{\tr(D_h T^{L-h})}{\tr T^L},\qquad a=r_1,\quad b=r_2.
\end{equation}
Indeed a one-cell contraction takes the difference of the two opposite-spin amplitudes, while the two-cell contraction identifies the two middle bits and sums over their common value. The factors two are from singlet normalization. The trial energy per cell is $ga-b$. Thus $c=b_{\rm lo}-ga_{\rm hi}$ is a valid shift for $g\ge0$ when the indicated one-sided bounds are available.

For $L=48$ and bond dimension ten, \pathcode{Hida/panels.py} computes the traces directly by integer powers with $S=1$ and checks the norm. The other records have $L=144$ and bond dimension $d=14$ or 32. The projected record \pathcode{Trace/projected.json} additionally satisfies $A_{01}=A_{10}$, so the trial is in the all-triplet subspace. The lower bound on $b$ there is $0.600370887763182>e$ as checked by \pathcode{Spin/project.py}. This is the strict projected energy test in Section~\ref{sec:tail}.

\subsection{A rank-one subtraction and rounded squarings}
For the longer trials take $S=2^{58}$. We describe \pathcode{Hida/LargeTrial/check.py}. The auxiliary integer matrix $X$ is part of the trial. Round $\mathrm{vec}(X)/2^{51}$ to an integer vector $w$ and form $R=T-ww^{\top}/S$. Round $R$ to a symmetric $H_0$ on grid $2^{-25}$, then round $H_i^2$ to $H_{i+1}$ on the same grid for $0\le i<5$. Each rounding costs at most $\epsilon=d^2/2^{26}$ in Frobenius norm. Let $t_5\ge\|H_5\|_F$ and $t_i\ge\sqrt{t_{i+1}+\epsilon}$ backwards. Then
\[
 \|R\|_{64}\le \rho:=t_0+\epsilon ,
\]
allowing outward rounding, where the subscript denotes the Schatten norm. Indeed $\|H_i\|_p^2=\|H_i^2\|_{p/2}$ for these symmetric matrices, and each norm of order at least two is bounded by the Frobenius norm on the error. Iterate the triangle inequality from order 64 to order two.

For eigenvalues $\lambda_i$ of $T$ and $s_i$ of $R$ in decreasing order, rank-one interlacing gives $\lambda_i\ge s_i\ge\lambda_{i+1}$. Charge each positive $\lambda_i$ for $i>1$ to $s_{i-1}$ and each negative one to $s_i$. The indices are distinct and the charged absolute values dominate. Hence
\[
 \sum_{i>1}|\lambda_i|^p\le\rho^p\qquad(p\ge64).
\]
For the integer implementation the four tensor products sum in absolute value to at most $4\cdot2^{58}$ per entry and $|w_j|\le2^{30}$. Subtraction and rounding fit signed 64 bits. At each subsequent squaring integer entries have size at most $2^{25}$, checked before use. The sum of absolute products is at most $1024\cdot2^{50}=2^{60}$. The final sum of row norms and all unscaled contractions use unbounded integers.

\subsection{The leading term}
Set $v=\mathrm{vec}(X)/\|X\|_F$, $\mu=v^{\top}Tv$ and take $\sigma\ge\|Tv-\mu v\|$. These are evaluated by integer contractions and outward square roots. The checks $\mu>\rho>0$ and $\sigma<\mu-\rho$ imply $\mu\le\lambda_1\le\mu+\sigma$. Indeed some eigenvalue lies within the residual radius, and only the top one can do so. For its unit vector $u$, the component of $v$ perpendicular to $u$ is bounded by $\sigma/(\mu-\rho)$. If $L_h$ bounds $\|D_h\|$, the difference of the two rank-one projectors in trace norm gives
\[
 |u^{\top}D_hu-v^{\top}D_hv|\le 2L_h\sigma/(\mu-\rho).
\]
Use $L_1=\|C\|_F^2/(2S)$ and $L_2=\sum_{ij}\|B_{ij}\|_F^2/(2S^2)$. In \eqref{eq:r} divide by $\lambda_1^L$. The subleading denominator is nonnegative and at most $(\rho/\mu)^L$. The subleading numerator has absolute value at most $L_h\mu^{-h}(\rho/\mu)^{L-h}$. Replacing $\lambda_1^{-h}$ by $\mu^{-h}$ costs at most $h\sigma/\mu^{h+1}$. Consequently
\[
 \left|r_h-\frac{v^{\top}D_hv}{\mu^h}\right|
 \le \frac{L_h}{\mu^h}
 \left(2(\rho/\mu)^{L-h}+\frac{2\sigma}{\mu-\rho}+\frac{h\sigma}{\mu}\right).
\]
The endpoints are rounded outwards to $10^{-15}$ and intersected with $[0,1]$, the physical projector range. The small direct enumerations in \pathcode{Hida/LargeTrial/controls.py} check the contraction convention separately.

\section{Thermal trace enclosures}\label{app:spectra}
This appendix explains how to obtain all spectral inputs from the Hamiltonians. The output files are summaries. A decisive check must regenerate the proposed columns and recheck them, since the large column arrays are not part of the release. Section~\ref{app:verification} gives the commands.

\subsection{Four-cell upper bounds without diagonalization}
In the first range let $g=p/q$ with integers $q>0,p\ge0$. Form
\[
 A_\theta=2q(4gI-H_4^\theta)
 =2p\sum_{\rm intra}(I-Q)+2q\sum_{\rm inter}Q^\theta,\qquad
 0\preceq A_\theta\preceq 8(p+q)I .
\]
Here the superscript means that only the seam is twisted. In the bit basis an opposite pair contributes its diagonal and flip from $2Q=I-\mathrm{Swap}$. The seam flip gets a factor $1,-1$ or $\zeta^{\pm1}$ for the three angles. Compute in $\Z[\zeta]$ using $\zeta^2=-1-\zeta$. Magnetization is conserved and complementary bit counts give conjugate matrices. All power traces are real. For a block of dimension $d$ obtain its first $d$ power traces by applying the matrix repeatedly to each coordinate vector. Newton's identities
\[
 k c_k=-\sum_{j=1}^k c_{k-j}\tr A_\theta^j,\qquad c_0=1
\]
in that block give the monic characteristic coefficients. Check exact divisibility and use Cayley--Hamilton to extend the traces through degree 480. The total first moment is checked against $256(6p+2q)$.

At time 14 the required ratio is $\tr\exp(14 A_\theta/(2q))/\exp(56(g+c))$. The numerator argument has norm at most $y=56(1+g)\le196$. The tail of its trace after degree 480 is bounded by $512y^{481}/481!$ since the subsequent term ratios are below $1/2$. For a lower bound on the denominator round $c$ down to $10^{-9}$ and take the degree-480 Taylor sum at the resulting nonnegative exponent. The upper bound is rounded up on the same grid. These operations are rational.

\subsection{Block construction for the longer tests}
A twist about $z$ may be distributed uniformly by a gradual rotation of the cells. Each exchange raising the earlier cell gets phase $\exp(\ii\theta/n)$, with the reverse move conjugated. The choice of orientation leaves the traces unchanged. The uniform gauge commutes with translation $\tau$ by one cell. Magnetization is also conserved. In the mixed chain the computational digit is a pair of bits. Each opposite-spin bond has diagonal and flip coefficients $(g/2,-g/2)$ inside a cell and $(-1/2,1/2)$ between cells before the phase. In the unscaled spin-one chain the digit is $m=-1,0,1$, the diagonal sums $m_i m_{i+1}$, and each allowed unit exchange has coefficient one.

For a representative $x$ of a translation orbit of period $r$, retain momentum $k$ only when $kr\equiv0\bmod n$. The normalized basis vector is $r^{-1/2}\sum_{a=0}^{r-1}\e^{2\pi\ii ka/n}|\tau^a x\rangle$. If acting on $x$ yields a move with amplitude $v$, charge transfer $\sigma\in\{0,\pm1\}$ and target $\tau^p y$ of orbit length $l$, its contribution in this block is
\begin{equation}\label{eq:phase}
 v\sqrt{r/l}\exp\!\left(\frac{\ii\pi}{3n}(-6kp+\mathrm{TW}\,\sigma)\right),
 \qquad \mathrm{TW}=0,3,2
\end{equation}
for the three angles. This follows by summing over source translates. Stabilizer choices give the same phase. Spin reversal with complex conjugation pairs magnetizations of opposite sign, potentially at opposite momenta. We count nonzero magnetizations twice when using only the positive ones. With no twist, complex conjugation also pairs $k$ with $n-k$ in a fixed magnetization. The partial computation can retain just one of these with the appropriate multiplicity. Zero magnetization and self-conjugate momenta are not doubled in their respective operations. The programs check the full dimension when constructing full spectra.

For the partial mixed-chain computation it is useful to diagonalize the penalty first. With right spin first inside each ket use the ordered basis
\[
 |\downarrow\downarrow\rangle,\quad
 (|\downarrow\uparrow\rangle+|\uparrow\downarrow\rangle)/\sqrt2,\quad
 (|\downarrow\uparrow\rangle-|\uparrow\downarrow\rangle)/\sqrt2,\quad
 |\uparrow\uparrow\rangle .
\]
The diagonal penalty is $g$ times the number of digits equal to 2 (zero-based). Put $z=2S^z$ and $p=\sqrt2 S^+$ for each constituent. With the earlier cell the low digit, four times the intercell term is
\[
 z_L\otimes z_R-I+p_L^{\top}\otimes p_R+p_L\otimes p_R^{\top}.
\]
The last two terms have opposite flux signs. The matrices in this basis are integral, with at most five nonzero contributions per source digit pair over the three flux classes. The operator used for verification retains the original complex blocks \eqref{eq:phase}. The real reduction, cached projections during an individual run, low-rank approximation and iterative eigensolver supply candidate vectors only.

\subsection{Dyadic error and residual checks}
Let $S=2^{46}$ here. The integer kernels use this denominator for energy labels and Hamiltonian entries. For \eqref{eq:phase}, bound $\pi$ between consecutive multiples of $10^{-30}$ via $16\arctan(1/5)-4\arctan(1/239)$ and 24 alternating terms with first omitted term bound. Reduce the phase multiplier of $\pi$ to $[-1,1]$. The cosine and sine use degrees 50 and 51, with remainder at most $4^{51}/51!<10^{-29}$. Use integer square root at scale $10^{30}$ for the orbit factor. Since $r,l\le12$ and all amplitudes have magnitude at most 30000, the error before dyadic rounding is below $10^{-22}$ per component. Allow $2/S$ in complex norm for each raw term, including final rounding. For the exact block $H$ and its rounded matrix $H_0$ this gives
\[
 \|H-H_0\|_F\le 2b\sqrt d/S,\qquad
 b=\begin{cases}5n+1&\text{mixed chain in triplet and singlet basis},\\
 2n+1&\text{other blocks}.
 \end{cases}
\]
Indeed $b$ bounds the number of contributions per column, including a diagonal term. This bound tolerates collisions.

Let $U$ be a matrix of proposed columns with a real diagonal of labels $\Lambda$. Both kernels verify $\sigma_{\min}(U)>1/2$, $\|U\|<2$ and an upper bound $\xi$ on $\|HU-U\Lambda\|_F$. We give the two implementations before proving their implications.
\begin{itemize}
\item \pathcode{Trace/verify.cc} checks a full square proposal with $d\le2048$ and denominator $S$ for $U$. Round its real and imaginary components to grid $2^{-14}$ to get $C$. Exact Gram row sums give $\|C^*C-I\|\le1/2$, and $\|U-C\|_F\le\sqrt2\,d/2^{15}\le\sqrt2/16$. These imply the singular-value bounds. If $w$ is the maximum absolute real or imaginary residual component for $H_0$, rounded up in units of $1/S$, take
\[
 \xi=(2dw+4b\lceil\sqrt d\rceil)/S .
\]
\item \pathcode{Trace/sparse.cc} checks a rectangular proposal with $d\le20000$, at most 12 columns and denominator $2^{51}$ for $U$. The direct Gram row sums give $\|U^*U-I\|\le1/16$. Round the absolute value of each real and imaginary residual component for $H_0$ up in units of $1/S$, and let $a$ be the sum of their integer squares. Take
\[
 \xi=(\lfloor\sqrt a\rfloor+1+4b\lceil\sqrt d\rceil)/S .
\]
\end{itemize}
The $4b$ terms include the assembly error times $\|U\|$. No Hermiticity is required of the rounded matrix.

Write the polar decomposition $U=VB$ with $V$ an isometry, $B>0$, and put $R=HU-U\Lambda$, $X=V^*HV-\Lambda$. Then
\[
 XB+BX=V^*R+R^*V.
\]
Diagonalize $B$ to see $\|X\|_F\le\|R\|_F/\sigma_{\min}(U)\le2\xi$. In the square case this suffices by Weyl's inequality to match the full spectrum within $2\xi$. In the rectangular case
$\|(I-VV^*)HV\|_F\le\|R\|_F\|B^{-1}\|\le2\xi$.
In coordinates extending $V$, replace the upper diagonal block of $H$ by $\Lambda$ and set the off-diagonal blocks to zero, leaving the lower block unchanged. This changes the operator by at most $4\xi$ in operator norm. Ordered Weyl comparison therefore matches the proposed labels to \emph{distinct eigenvalue indices}, counting multiplicity, within $4\xi$. They need not be the lowest ones. Related partial-spectrum arguments appear in \cite{ritz,odd}.

\barhead{Integer bounds}
The native kernels require 32-bit \texttt{int}, 64-bit signed entries and signed 128-bit products. The full kernel bounds the squared norm of each coarse column in integer units by $3\cdot2^{28}/2$. Cauchy--Schwarz bounds every partial coarse dot product by this quantity. Fine entries are bounded by $3S/2$ and matrix and label entries by $2^{61}$. Even $2d+1$ products per real residual component fit signed 128 bits. For the partial kernel the bounds on unscaled components of $U$ and the sparse contribution array are $2^{52}$ and $2^{51}$. The Gram components are below $2^{120}$, with the subsequent row-sum test guarded entrywise. The diagonal residual is at most $2^{114}$. At most $10^6$ complex contributions of component size at most $2^{104}$ keep the accumulation below $2^{125}$. Squared rounded residuals are guarded before and after accumulation. Array shape, contiguous storage and the corresponding index constraints are checked in the callers and kernels.

\section{Missing levels, exponential bounds and the continuum}\label{app:arithmetic}
\subsection{Recovering trace bounds from partial lists}
Use inverse temperature $b$ and a shorter one $b_0=b/r$ with integer $r$. Suppose $L_0$ is a lower bound on the matched weights at $b_0$ and $U_0$ an upper bound on the entire trace there. As the labels are matched to genuine indices, the sum of unmatched weights at $b$ is at most $(U_0-L_0)^r$. Add this quantity to the upper bound for the matched part at $b$, and add zero to the lower bound. This allows missing levels anywhere in the spectrum.

For the mixed chain at a given knot the reference shift is $c_0=0.60037+0.29/g$. Use $(b,r)=(43,4)$ with full lengths $4,5,6$ at $b_0$ and partial lengths $7,\ldots,10$ at both times. Length 6 at 43 is fully enclosed. For the unscaled spin-one Hamiltonian use shift $\kappa$ and $(b,r)=(49/4,5)$. Full lengths $4,\ldots,8$ give the first traces. At $b_0$ use $6,7,8$ with all three twists to bound the missing weight at lengths $9,\ldots,12$. The actual target twists for the latter are zero and $\pi$.

Here is the interpolation at the shorter time. Use \eqref{eq:sectors} and write $s_k$ for any one list's signed moments at consecutive lengths $d,d+1,d+2$, with $d=4$ or 6. All individual eigenvalues have $|x|\le h$ for $h$ an upper bound on $s_{d+2}^{1/(d+2)}$. For even $k=d+2p$ with $p\ge1$,
\begin{equation}\label{eq:jens}
 \frac{s_{d+2}^p}{s_d^{p-1}}\ \le s_k\le h^k .
\end{equation}
Use Jensen on the masses $x^d/s_d$ and the variable $x^2$, and the norm comparison for the upper bound. The programs check a positive lower bound for $s_d$.

For $k=d+p$ with $p=3,5$, majorize $x^p$ by the quadratic interpolating at $s$ twice and $h$ once,
\[
 L(x)=s^p+p s^{p-1}(x-s)+
 \left(\sum_{j=2}^p \binom{p}{j}s^{p-j}(h-s)^{j-2}\right)(x-s)^2.
\]
The Hermite remainder has the sign of $(x-s)^2(x-h)$ up to a nonnegative factor, since the third derivative is nonnegative on the real line. The formula also holds by continuity for coincident nodes. Multiplication by $x^d$ and summation gives an upper bound from the three available moments. Negating the eigenvalues gives a lower bound. The choice of $s$ affects only sharpness. The code normally uses a rational approximation to $(h s_{d+1}-s_{d+2})/(h s_d-s_{d+1})$ from midpoints. All coefficient signs are respected when enclosing the resulting linear form. These statements hold at finite cutoff. If needed enlarge $h$ and the moment intervals by an arbitrarily small error and take the limit with $s$ fixed. Finally reconstruct physical traces by the first line of \eqref{eq:sectors}.

\subsection{Positive exponential enclosures}
In \pathcode{Trace/enclose.py}, an exponent below $-64$ costs at most $2^{-64}$. Otherwise the upper argument is checked to be at most 64. For $|x|/64\le1$ bound the positive degree-28 series by Horner arithmetic with floors and ceilings in units of $2^{-90}$. Its tail is at most $2/29!\le2^{-90}$. Include one upper unit, square the interval six times and invert with outward rounding if the original sign was negative. For rounded labels with absolute error at most $a$, the checker requires $y=ba<0.01$. It multiplies the lower trace by $1-y$ and divides the upper trace by $1-y$, valid by $\e^{-y}\ge1-y$. In the strong-coupling scalar test, exponents in $[0,1)$ use degree 15 plus twice the first omitted term as an upper bound.

\subsection{Coverage between knots}
For any affine Hermitian matrix $X(g)$ with derivative $D$, the second derivative of $\tr\exp X(g)$ is
\[
 \int_0^1\sum_{i,j}|D_{ij}|^2\e^{(1-s)\lambda_i+s\lambda_j}\,\dd s\ \ge0
\]
in an eigenbasis of $X(g)$. This follows by differentiating the exponential under the trace. Hence each fixed-length trace at a fixed twist and a common affine shift is convex in $g$. Different panels can use different shifts. The argument applies to the exact affine trace, even when endpoint arithmetic bounds it by a grid value. Similar interpolation of log traces for a ladder appears in \cite{kmecl}.

In the first range upper bounds at both endpoints control the whole interval. The trial file is checked to tile $[0,5/2]$ without gaps. In the second range each panel uses two more points, one panel width outside each endpoint. For a trace with endpoint bounds $[l_0,u_0],[l_1,u_1]$ and exterior upper bounds $u_-,u_+$, the code uses
\[
 \max\{0,\min(l_0,2l_0-u_-),\min(l_1,2l_1-u_+)\}
 \ \le Z\le\max(u_0,u_1).
\]
The lower comparisons extrapolate the exterior secants to the interior. This gives a box for every signed test. The 60 intervals use 63 distinct spectral points.

In the third range, \pathcode{Path/knots.json} has 168 increasing integer coordinates divided by 1000. The first and last, $5.4$ and $2150$, are guards. At each panel reuse its single affine trial function $c(g)=b_{\rm lo}-g a_{\rm hi}$, evaluated separately at each of the four points. Rescale the reference trace enclosure at length $m$ by $\exp(43m(c_0(g)-c(g)))$, outward. Write the points as $y<l<r<z$, parameterize the panel by $x=(g-l)/(r-l)$, and denote trace lower and upper bounds by $L_j,U_j$. For a positive coefficient use the upper chord $(1-x)U_l+xU_r$. For a negative coefficient use the lower bound
\begin{equation}\label{eq:envelope}
 \max\left\{0,\quad L_l+x\frac{r-l}{l-y}(L_l-U_y),\quad
 L_r-(1-x)\frac{r-l}{z-r}(U_z-L_r)\right\}.
\end{equation}
For each form of \eqref{eq:six}, multiply through by 12 and use the physical coefficients from \eqref{eq:sectors}. The resulting upper bound is piecewise affine in the \emph{same} $x$ for all terms. Evaluating at the two endpoints and every pairwise intersection of lines within each maximum suffices. This proves each inequality throughout the panel. Both \pathcode{Path/cover.py} and the separate checker \pathcode{review/independent.py} in the package root evaluate this implication using rational arithmetic. The latter takes the spectral and trial enclosures as explicit inputs.

\section{Reproduction and trust boundaries}\label{app:verification}
The repository \paperlink{https://github.com/DamienHarry/hida-spin-chain/tree/v2.0.0}{DamienHarry/hida-spin-chain, version 2.0.0}
contains two complementary checks. The formal proof is in
\pathcode{formal/}. The numerical reconstruction uses the script at
the repository root, the kernels in \pathcode{cert/} and the controls
in \pathcode{review/}. The two scripts named \pathcode{replay.py}
have different roles. Use fresh output directories.

\barhead{Checking the main statements}
Begin with \pathcode{formal/Lean/HidaVerified.lean}. The theorem
\pathcode{Hida.Verified.inputs} supplies the four spectral inputs by
combining \pathcode{Range27.cover}, \pathcode{Region60.cover},
\pathcode{Segment165.cover} and \pathcode{SpinBits.verified}. In
particular the gap and string statements in this file have no
unproved finite-data premise. \pathcode{HidaCorollaries.lean} supplies
the local excitation bounds, the physical connector and the normalization
of unit exchange. \pathcode{HidaRates.lean} adds the quantitative
estimates in Corollary~\ref{cor:rates}.

From \pathcode{formal/}, {\small\texttt{python3 -ISB replay.py --inspect}}
checks the inventory and the included source files. For a nine-module test, use the pinned Lean and
Mathlib environments and run the following command.
\begin{center}
\small\texttt{python3 -ISB replay.py --build --only JointTrace --out trial}
\end{center} For the full chain of implications through
\pathcode{HidaRates}, replace \pathcode{JointTrace} by
\pathcode{HidaRates}, add \pathcode{--fetch} for the release archives
and choose a new output directory. The repository specifies the
environment and resource requirements. Merely inspecting the inventory
does not invoke Lean.

The full index has 12\,450 modules and 41\,352 axiom reports. The
transitive import closure of \pathcode{HidaRates} has 12\,414 modules
and 41\,288 reports. The other 36 modules are separate checks. Of
the indexed sources, 7\,439 hold large witnesses distributed in 19
archives. The archive and individual source digests are recorded
separately. The compiler checks used Lean 4.36.0 at trust level zero.
The reported dependencies are subsets of \pathcode{propext},
\pathcode{Classical.choice} and \pathcode{Quot.sound}. The counts
refer to source modules and reports, not to distinct mathematical
results.

\barhead{Numerical replay}
Run {\small\texttt{python3 -B replay.py --jobs 4 --out work}} from the package root. This builds the two C++ kernels from source and checks the trial tensors, all three finite parameter covers, the projected input, the cluster inequalities, the connector arithmetic and the final rational recurrence. A new replay used Python 3.12.3, NumPy 2.3.5, SciPy 1.18.1 and a C++17 compiler with signed 128-bit integers. Assertions must be enabled. The floating-point routines generate candidates. Their outputs are quantized and tested by integer or rational inequalities. A different solver can change margins or fail to find an adequate proposal. No predicted eigenvalue ordering is accepted as proof.

\begin{center}
\small
\begin{tabular}{@{}p{.29\linewidth}p{.63\linewidth}@{}}
\toprule
Program group & Role in the argument\\
\midrule
\pathcode{Hida/panels.py}&Four-cell trace powers, 48-cell trials, first interval.\\
\pathcode{Hida/LargeTrial/}&Integer finite-period 144-cell enclosures and controls.\\
\pathcode{Trace/sweep.py}&Six-cell tests on the second interval.\\
{\raggedright\pathcode{Trace/enclose.py}\newline\pathcode{Trace/mixed.py}}&Momentum blocks, proposed levels, residual checks and thermal bounds.\\
\pathcode{Trace/lift.py}, \pathcode{Path/}&Shorter moments, partial spectra and affine envelopes on 165 panels.\\
\pathcode{Spin/proof.py}&Recompute all 18 projected trace bounds.\\
\pathcode{Spin/tail.py}, \pathcode{Spin/project.py}&Local matrices, tail estimates, projected trial and common recursion.\\
\pathcode{review/independent.py}&Second rational envelope checker, given anchor and trial enclosures.\\
\bottomrule
\end{tabular}
\end{center}
A separate control, \pathcode{review/dual_control.py}, checks both seam signs and both strings on the physical parity basis for 2 through 7 cells. It also tests the nonincreasing-penalty moves on every interior word with every end-sign choice and target in those lengths. These finite controls do not replace the algebraic proofs.

Two additional stand-alone checks address errors that the rational envelope comparison cannot detect. \pathcode{review/cluster_control.py} reconstructs both five-site tests on ten physical spins by bit swaps, Gram matrices and rational Schur complements. \pathcode{review/block_control.py} compares 647 momentum blocks with direct single-seam action on small rings. The largest absolute entry of the intertwining residual in this floating-point diagnostic was below $2\cdot10^{-14}$. No enclosure relies on this diagnostic.

\barhead{Structure of the spectral proof}
The original fifteen modules under \pathcode{cert/Lean/} give a compact
introduction to the argument. Their 117 reports cover, in particular,
the abstract implication \pathcode{Hida.Path.uniform_path}. The full
proof in \pathcode{formal/} both instantiates the model and supplies
the finite bounds needed by that implication.

In \pathcode{HidaModel.lean}, \pathcode{Hida.Model.transfer}
starts with the two Pauli spins. In the singlet and Cartesian
triplet basis, a rotation $G$ acts by $1\oplus G$. The code verifies
the change of basis and the covariance identities, including the
orientation of the twist. The proof uses the matching expansion
of Section~\ref{sec:match} also for the unprojected system. It puts
$I+h(I/4-gQ)$ at an empty cell, with $h$ the time step. On a
matching edge the right letter is $S_R^a$ and the left letter
is $-S_L^a$. A diagonal change of auxiliary basis moves the full
factor of $h$ on one end of the edge to $\sqrt h$ at each end.
This permits differentiation at zero in the first representation
and a Hermitian transfer in the second. The trace identity is exact
at each positive cutoff. A norm product formula passes to the
physical trace. The resulting \pathcode{Hida.Model.gap_of_seeds}
requires only \pathcode{Hida.Path.FourRanges} for this chain.

The stronger reduction \pathcode{Hida.Sector.gap_of_panels} derives
these four pairs from short-ring hypotheses. It uses the two finite
rotation sectors, power-sum estimates, rational filter bounds and
the invariance of the desired inequalities under a common scalar
shift per cell. In particular, the centered values in the spin-one
table may vary independently by $30\cdot10^{-6}$ for the filter
argument. The projected calculation in \pathcode{VerifiedGrid.lean}
supplies this input.

\barhead{From local estimates to the final gap}
For the last range, \pathcode{Hida.Order.comparison_of_blocks}
uses the projected trial at 144 cells, a splitting into the two
physical subspaces, perturbation bounds and \eqref{eq:cluster}.
The projected and complementary levels can interleave. For each
set of eigenvectors of the full Hamiltonian, projection onto the
comparison eigenvectors with energy at most the largest energy in
that set is injective on its span, by the quadratic-form bound.
Hall's theorem therefore matches levels with multiplicity.
Deleting the heaviest term of the full trace removes at least as
much weight as deleting the term matched to the projected ground
state. This proves the excited-trace comparison even with ties.

The four groups of inputs are listed below. The first three rows
refer to the Hamiltonian with a uniform shift per cell. Step sizes
and temperatures in this table apply to the short traces, before
the power comparison.
\begin{center}
\small
\begin{tabular}{@{}p{.19\linewidth}p{.34\linewidth}p{.39\linewidth}@{}}
\toprule
Lean structure & Trace data & Additional condition\\
\midrule
\pathcode{First} & Three traces on four cells at time $14$. &
A trial on 48 cells and the scalar tests on their upper bounds.\\[3pt]
\pathcode{Second} & Moments on four through six cells at time $22$. &
A trial on 144 cells and the degree-six filter.\\[3pt]
\pathcode{Third} & Moments on six through ten cells at time $43$. &
A trial on 144 cells and three polynomial filters.\\[3pt]
\pathcode{Grid} & Two seams on four through twelve projected cells at time $49$. &
Strict componentwise error below $3\cdot10^{-5}$.\\[3pt]
\pathcode{FiniteInputs} & The four preceding rows. &
No further variational hypothesis on the projected chain.\\
\bottomrule
\end{tabular}
\end{center}

\barhead{An independent five-cell certificate}
The comparison for the strong end can be verified directly in the
Cartesian basis. Its advantage is that the three trial colors are
orthonormal. Write $s_i$ for the singlet projector on cell $i$.
For a triplet input $\psi$ let $d_i=\|s_i s_{i+1}V_i\psi\|^2$.
For the center of a three-cell interval, the local contribution is
\[
 \|s_{i+1}(V_i+V_{i+1})\psi\|^2-\tfrac34(d_i+d_{i+1}).
\]
Indeed, each pair of singlets has been counted twice with weight
one. The two subtractions leave weight $1/2$, as required by the
inverse number operator. Restriction to the interval fixes all
exterior letters and sums over the resulting orthogonal subspaces.
Successive rotations of the cells remove the seam on this open
interval and preserve the singlet projectors.

For each row in Section~\ref{sec:cluster}, multiply the five-site
form by $2\cdot10^{10}$ and call the resulting integer matrix $M$.
The Lean proof identifies the entries of $M$ with the microscopic
operators, including the opposite imaginary signs in the two
one-singlet amplitudes. It then verifies an integer factor $L$ with
\[
 10^4 M=L^*L+4\cdot10^{10} I+E,\qquad
 \max_{ij}|E_{ij}|\le10^8 .
\]
For $z\in\mathbb C^{243}$, the error costs at most
$243\cdot10^8\|z\|^2$, strictly less than the reserve.
This follows by applying $2|z_i z_j|\le |z_i|^2+|z_j|^2$ to every
entry. Both certificates are checked in the kernel. No accuracy
assumption on the computation used to find $L$ enters the proof.
The declaration \pathcode{Hida.IntegerTest.all_clusters} proves
\eqref{eq:cluster} for every $n\ge5$ and every rotation.
The Bell change of basis and the splitting used in the comparison
are proved in \pathcode{Hida.Tensor.split_chain}.

\barhead{An open-interval trial for the projected model}
Here is a proof of the projected energy test that avoids high powers
of a rounded transfer matrix. Its input is a positive diagonal matrix
$X$ and three real symmetric $32\times32$ matrices $B_a$, whose
entries are integers divided by $2^{50}$. The witness is stored in
\pathcode{TrialInput.lean}. The code checks a strictly positive
diagonal and an entrywise bound off the diagonal for
\[
 R=X-\sum_a B_a X B_a .
\]
The smallest diagonal exceeds 32 times the latter bound. In particular
$R\succeq0$. The Hermitian matrix
$Y=X^{-1/2}(X^{1/2}RX^{1/2})^{1/2}X^{-1/2}$ satisfies $YXY=R$.
At alternating sites multiply the three letters by the phases
$(1,\ii,1)$ and $(1,-\ii,1)$, respectively. Give $Y$ a separate
label with the first physical letter and zero for the other two.
Write $F_{h,a}$ for this family at a given site, including both labels.
Then
\[
 \sum_{h,a} F_{h,a} X F_{h,a}^*
  =\sum_{h,a} F_{h,a}^* X F_{h,a}=X.
\]
For fixed auxiliary endpoints $i,j$ and a fixed label at each site,
the $(i,j)$ entry of the ordered product defines a trial vector.
Mix their outer products with weights $X_{ii}X_{jj}$ and sum over
all labels. The two identities give total mass $\tr X^2$ and reduce
any interior bond average to a two-site calculation.

For the negative intercell projector, retaining only the original
label on the two observed cells gives an upper bound because each
omitted branch contributes a nonpositive expectation. Put
$P_{ab}=B_a B_b$ and $s=(1,-1,1)$. With
$\langle U,V\rangle_X=\tr(XU^\top XV)$ the retained expectation,
divided by the total mass, is
\[
 \frac{\sum_{a,b}\left(s_a s_b\langle P_{ab},P_{ba}\rangle_X
 -\langle P_{ab},P_{ab}\rangle_X-\langle P_{aa},P_{bb}\rangle_X\right)}
 {4\tr X^2}\le -0.6003708 .
\]
The inequality is checked over integers. On closing the interval
we may again discard the negative contribution of one bond.
Thus at even length $L$ the ground energy after the shift $eL$ is
at most $eL-0.6003708(L-1)$. For any even $n\ge2$ choose
$L=2n+2100002$. This bound is negative, and the even-length
comparison gives nonpositive energy at $n$. This is the content
of \pathcode{Hida.OpenChain.projected_cool}. The strong-coupling
comparison is now \pathcode{Hida.Sector.strong_comparison}.

\barhead{Finite-coupling trials}
For a separate certificate on the three bounded ranges, keep the
two spin indices of a cell. Write $A_{ab}$, $a,b\in\{0,1\}$, for
the real matrices of one record after division by $2^{50}$. They
satisfy $A_{ab}^{\top}=A_{ba}$. The integer tests check the row
sums of absolute off-diagonal entries against the diagonal of
\[
 R=X-\sum_{a,b}A_{ab}X A_{ab}^{\top}.
\]
Thus $R\succeq0$. Transposing all the letters permutes them, so
the same $Y$ with $YXY=R$ completes both fixed-point identities.
The extra branch occupies only the $00$ component before the
alternating change of spin coordinates. Its onsite singlet cost
vanishes. On the links we may discard all contributions involving
this branch, by the sign of the interaction.

Write $\|A\|_X^2=\langle A,A\rangle_X$. The alternating orientations
give the same pair of bounds, an upper bound $d$ on the singlet
cost and a lower bound $c$ on the retained link benefit:
\[
 \frac{\|A_{01}-A_{10}\|_X^2}{2\tr X^2}\le d,\qquad
 \frac{\sum_{a,b}\|\sum_k A_{ak}A_{kb}\|_X^2}{2\tr X^2}\ge c.
\]
Dropping the closing link costs at most the one missing term in
this estimate. For $g\ge0$ the resulting bound on the ground energy
is $N(gd-c)+c$. Compare each fixed even size with arbitrarily long
even rings and divide by the length. The boundary correction then
vanishes. The statement \pathcode{Hida.Mixed.OK.trial} gives the
shift $c-gd$ for every even size at least two. Each of the 252
records is checked independently.

\barhead{From nodes to intervals}
For a fixed record, the shifted Hamiltonian is affine in $g$.
At an interior coupling take its orthonormal eigenbasis. For each
basis vector, convexity of the scalar exponential bounds its
contribution by a convex combination of the two endpoint
expectations of the exponential, using Jensen's inequality in
each endpoint eigenbasis. Summing proves convexity of the trace,
including at degeneracies.

On an interval $[l,r]$, the chord through upper bounds at $l,r$
lies above the trace. For a lower bound, extrapolate the chord
from the previous node to $l$ and the chord from $r$ to the next
node. Use upper bounds at the two exterior nodes and lower bounds
at $l,r$. Both extrapolations lie below the curve. Their mean
still does, and rounding its endpoint values down preserves this
property. A signed linear combination now has a single affine
upper bound, obtained by choosing the appropriate line for each
sign. It suffices to test the two ends of this line.

The declaration \pathcode{Hida.Chord.TraceInputs.finite} uses
these bounds with the variational certificates. Its abstract hypotheses comprise
trace enclosures at finitely many nodes and the eighteen
projected entries. For the three successive ranges,
the numerical replay of these particular bounds gave the
following downward-rounded minima of one minus the ratio of
the tested upper bound to its cap.
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Coupling range & Intervals & Tests & Minimum relative margin\\
\midrule
$[0,5/2]$ & 27 & 81 & $0.000367070760$\\
$[5/2,11/2]$ & 60 & 240 & $0.000829908846$\\
$[11/2,2000]$ & 165 & 990 & $0.001058780969$\\
\bottomrule
\end{tabular}
\end{center}
The first row uses three polynomial tests on the upper bounds
alone. The other two use the signed bounds just described.
These margins belong to the indicated scalar inequalities.
They measure neither the size of the gap nor the precision
of a computed eigenvalue.

\barhead{A second numerical replay}
The first computation used Clang~18.1.3. A second build used
GCC~13.3.0 with undefined-behavior checks enabled for both C++
validators. The anchor files agreed byte for byte. The trial file
has 165 rows. Sorting them removes the effect of changing the number
of worker processes and gives identical files. For the original numerical construction, which uses different
bounds from the preceding table, the smallest relative margin
among the 990 long-range tests was bounded below by
$1\,110\,284/10^9$. The limiting test was the invariant-sector
filter on the interval $[1871.464,2000]$. Agreement tests the
implementation on these runs. It cannot catch an incorrect premise
shared by both computations.

\barhead{Finite-volume results}
The following entry points give bounds in the energy units of
\eqref{eq:model}. The size threshold counts cells. Each result
separates a simple lowest level, with all multiplicities retained,
for an arbitrary closing rotation.
\begin{center}
\small
\begin{tabular}{@{}llrr@{}}
\toprule
Entry point & Range & Cells & Gap\\
\midrule
\pathcode{Range27.finite} & $0\le g\le5/2$ & $n\ge24$ & $\log(80)/1344$\\
\pathcode{Region60.finite} & $5/2\le g\le11/2$ & $n\ge40$ & $\log(80)/2112$\\
\pathcode{Segment165.finite} & $11/2\le g\le2000$ & $n\ge72$ & $\log(80)/4128$\\
\pathcode{StrongEndpoint.lean} & $g\ge2000$ & $n\ge56$ & $\log(80)/2827$\\
\pathcode{Verified.spin_one} & triplet projection & $n\ge56$ & $\log(80)/2827$\\
\pathcode{Verified.pair_gap} & connector \eqref{eq:connector} & $n\ge56$ & $\log(80)/2827$\\
\bottomrule
\end{tabular}
\end{center}
The first row uses 28 couplings and three twists. The dyadic
vectors and spectral labels for every four-cell problem are checked
by integer arithmetic. A common reserve of $10^{-6}$ is added to
each original upper bound before testing the intervals. The second
and third rows cover every point of every closed interval, using
the signed interpolation bounds. The fourth row combines the
projected table with the open-interval trial and the five-cell
comparison.

To justify the fifth row, write the Hamiltonian in Bell coordinates as
$V+gN$, with $N$ the sum of the singlet projections and $J$ the
isometry of the triplet tensor product into $\ker N$. At fixed
volume, let $u_g$ be a unit ground vector. Comparison with any
unit vector in $\ker N$ shows that every accumulation point $u$
has zero penalty. For $g\ge2000$, write $\delta=\log(80)/2827$.
The gap inequality implies, for each triplet vector $w$,
\[
 \langle u_g,V u_g\rangle\|w\|^2+
 \delta\|Jw-\langle u_g,Jw\rangle u_g\|^2
 \le \langle Jw,VJw\rangle.
\]
Here we discarded a nonnegative contribution on the left.
At a limit point the same inequality holds for $u=Jv$.
It gives simplicity and the same gap for $J^*VJ$. All limit
points therefore have the same rank-one projection. This proves
convergence of the ground projections, independently of the
phases of $u_g$. In \pathcode{EndStrings.lean} both strings
compress to the same triplet observable, with the factors in
\eqref{eq:hs} and \eqref{eq:ts}. All these limits keep $n$ fixed.

\barhead{Checking the transport and the order parameter}
The Lean proof estimates local matrix elements directly. For a pair
of unit vectors $\phi_\sigma,\phi_{\sigma'}$ write
$F_{\sigma\sigma'}(A)=\langle\phi_\sigma,A\phi_{\sigma'}\rangle$.
The files \pathcode{SiteSplit.lean} and \pathcode{SiteGenerator.lean}
implement \eqref{eq:comm} and \eqref{eq:flow}. Differentiation of a
matrix element for a varying observable $A$ in the $s$ coordinate
gives $F_{\sigma\sigma'}(\dot A+[A,\dot gK])$. Three uses of this
identity suffice.

\begin{enumerate}
\item Compare the same local test on two rings, allowing the pair
of sectors to differ when the tests agree at $s=0$.
\item For two separated tests in one ring control
\[
 F_{\sigma\sigma}(AB)-
  \sum_{\tau=\pm1}F_{\sigma\tau}(A)F_{\tau\sigma}(B).
\]
At $s=0$ this difference vanishes for two disjoint intervals with
an untouched cell by \eqref{eq:cat}. For the odd endpoints only the
opposite sector contributes to the sum.
\item Run the single transition backwards. If all norm-one local
tests had small transition at the chosen coupling, then $X_i$ at
zero would have transition less than one. This supplies the positive
$a$ used after \eqref{eq:inside} without constructing a limiting
unitary.
\end{enumerate}

Here are details of the common estimate. In \pathcode{SiteLadder.lean}
the generator has local approximants of radius $k_0+16+2b$ with
per-site error bounded by $B/(1+b)^6$. Consecutive approximants
differ by at most $2B/(1+b)^6$. For tests of norm at most one on
intervals of radius $k\le D$, divide the error by $1+k$ and take
the largest value. Include a floor $1/(1+D)$ in this maximum.
For a fixed test at the maximum, conjugate it infinitesimally by
the part of the generator confined to its interval. This keeps the
norm at most one and cancels all commutators internal to the
interval. In the two-test estimate use the same local rule at
the two centers. A layer of radius $r$ has $O(1+r)$ translates
crossing the boundary. Each enlarges the radius by at most $2r$.
The ratio of weights is bounded by $1+2r$. If the enlarged radius
exceeds $D$, the floor times its weight is already at least one,
so the trivial norm bound suffices. The sum of these costs is finite
by the sixth power. The last full-ring remainder is also covered
by the floor, using the largest embedded layer on each ring.

Thus a first-contact comparison with
$(1+D)^{-1}\exp((B_1+1)s)$ bounds the weighted maximum, provided
it starts at the floor. A first contact from below is impossible
because the derivative along the conjugated test costs at most
$B_1$ times the comparison value. One may first enlarge the initial
value slightly to ensure strict inequality. The details, including
compactness over matrix tests, are in \pathcode{SiteBarrier.lean},
\pathcode{SiteWatch.lean} and \pathcode{SiteMatch.lean}.
With $B_1$ equal to \pathcode{Route.bound}, the resulting error is
\[
 \mathcal E(k,D)=\frac{(1+k)\exp(B_1+1)}{1+D},
 \qquad n\ge n_*+10D,\quad n_*=136+4k_0 .
\]
For a pair of rings the size condition applies to both. In the
two-test application require also $2D<d$. In the reverse application
choose $D$ so that $\mathcal E(1,D)<1$. The resulting $a$ can
be taken to be $1/(1+D)$. The files \pathcode{BinChargeTest.lean},
\pathcode{BinMeet.lean} and \pathcode{BinLower.lean} carry this
estimate through the comparison \eqref{eq:local}--\eqref{eq:inside}.

For strings take $D=\lfloor d/10\rfloor$ and $d\ge n_*$. The error
is at most $3\mathcal E(1,D)$, once for the two-test estimate
and twice for the change of amplitude in a square. Thus one may
use $K=60\exp(B_1+1)$ and $L=2B_1$ in Corollary~\ref{cor:rates}.
For a $k$-cell observable take $D=\lfloor n/20\rfloor$ and use the
folded observable of Section~\ref{sec:bulk}. If
$n\ge2(n_*+k+1)+20k$, the choices
\[
 K_A=20(1+\|\widehat A\|)(1+k)\exp(B_1+1),\qquad
 L_A=(1+\|\widehat A\|)(1+k)B_1
\]
suffice. These constants are defined through the localization
bounds and have not been optimized.

\barhead{Scope of the verification}
The bond-loop statements use \pathcode{HasSign}, expressed by a
continuous, nonzero real ground section with the specified closing
sign. The passage from this sign to the Berry phase in a real gauge
is explained in Section~\ref{sec:response}. The checks do not use a
numerical Berry integral. The excitation bounds concern fixed local
operators. The estimates make no claim about an open-chain spectrum
or a useful numerical value of the string order. Independent review
can begin with the seam convention, the triplet normalization and
the formulation of the limiting observables. Kernel checking tests
the stated formal propositions. It leaves their identification with
the physical quantities in the paper open to scrutiny.

\barhead{Cross-reference for readers}
The names in the right column are relative to
\pathcode{Hida.Verified}. The first block is in
\pathcode{HidaVerified.lean}, the second in \pathcode{HidaCorollaries.lean}
and the third in \pathcode{HidaRates.lean}.
\begin{center}
\small
\begin{tabular}{@{}p{.48\linewidth}p{.46\linewidth}@{}}
\toprule
Result & Declarations\\
\midrule
Gap and strict numerical bound & \pathcode{gap}, \pathcode{numerical}\\
Two strings and order of limits & \pathcode{strings}, \pathcode{first_limit}\\
Real loop signs, half turn and energy & \pathcode{responses}, \pathcode{half_sign}, \pathcode{flatness}\\
Projection and bounded path & \pathcode{spin_one}, \pathcode{connector}, \pathcode{conserved}\\
Local thermodynamic limits & \pathcode{local_limits}\\
\midrule
Lipschitz continuity of amplitudes & \pathcode{regularity}\\
Local excitations & \pathcode{local_excitation}, \pathcode{spin_excitation}\\
Physical connector and unit exchange & \pathcode{pair_gap}, \pathcode{unscaled}\\
\midrule
Finite and infinite string estimates & \pathcode{string_rate}, \pathcode{string_bulk_rate}\\
Simultaneous limits & \pathcode{string_joint}, \pathcode{local_joint}\\
Local bounds & \pathcode{local_rate}, \pathcode{local_speed}, \pathcode{strong_rate}\\
\bottomrule
\end{tabular}
\end{center}

\par\medskip
\phantomsection

\end{document}